\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools}
\usepackage[a4paper,textwidth=151mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,65,97}
\usepackage[colorlinks,allcolors=ink,pdftitle={Frobenius divisibility for fusion categories and their module categories}]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2,linktoc=all}
\hypersetup{pdfauthor={Sebastian Burciu, S\'ebastien Palcoux and Ce Shen}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\overline{\mathbb Z}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\coev}{\mathrm{coev}}
\newcommand{\evr}{\widetilde{\mathrm{ev}}}
\newcommand{\coevr}{\widetilde{\mathrm{coev}}}
\newcommand{\HH}{\mathrm{HH}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ptr}{\operatorname{ptr}}
\newcommand{\sph}{\operatorname{Sph}}
\newcommand{\bul}{\mathbin{\cdot}}
\newcommand{\tens}{\otimes}
\newcommand{\bo}{\boxtimes}
\newcommand{\bideg}{\mathfrak a}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathcal N}
\newcommand{\B}{\mathcal B}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\rot}{\operatorname{rot}}
\title[Frobenius divisibility in fusion categories]{Frobenius divisibility for fusion categories\\ and their module categories}
\author{Sebastian Burciu}
\address[S. Burciu]{Institute of Mathematics ``Simion Stoilow'' of the Romanian Academy,
P.O. Box 1-764, RO-014700 Bucharest, Romania}
\email{sebastian.burciu@imar.ro}
\author{S\'ebastien Palcoux}
\address[S. Palcoux]{Beijing Institute of Mathematical Sciences and Applications,\newline
Huairou District, Beijing 101408, China}
\email{sebastien.palcoux@gmail.com}
\author{Ce Shen}
\address[C. Shen]{Beijing Institute of Mathematical Sciences and Applications,\newline
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\dedicatory{GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}

\begin{document}
\begin{abstract}
We prove a categorical form of Kaplansky's sixth conjecture.
For a simple object $X$ of a complex fusion category $\C$, the
positive square root of its squared norm divides the global dimension
of $\C$ in the ring of algebraic integers. The global dimension of
the subcategory generated by $XX^*$ already suffices. No pivotal
structure is required. In particular, the degree of each simple
module over a finite-dimensional semisimple quasi-Hopf algebra over
$\CC$ divides the dimension of the algebra. We prove the corresponding
divisibility for module categories and deduce the strong Frobenius
property for every pseudo-unitary fusion category. We extend the
method of an anonymous author using Hochschild chains of
invariant morphisms and a weighted determinant estimate for partial traces.
\end{abstract}
\maketitle
\markboth{S. Burciu, S. Palcoux and C. Shen}{Frobenius divisibility in fusion categories}

\begingroup
\linespread{1.15}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
The degree of an irreducible complex representation of a finite group
divides the order of the group. Kaplansky's sixth conjecture asks for
the same divisibility for finite-dimensional semisimple Hopf algebras
\cite{EtG,Kap}. The recent preprint~\cite{K} proposes a proof of this
conjecture. We extend its method
to complex fusion categories and their module categories.

There are two natural ways to formulate this question for a fusion
category. One uses categorical traces, the other Frobenius--Perron
dimensions. They agree in the pseudo-unitary case. In general, even
for a modular category, the global dimension and the Frobenius--Perron
dimension may lie in distinct Galois orbits
\cite[Remark 8.26]{ENO}. We answer the categorical question without
assuming a pivotal structure.

Throughout, fusion categories are over $\CC$ unless we explicitly
extend scalars. We write $\OO$ for the ring of algebraic integers.
For a simple object $X$ let $|X|^2$ denote its squared norm in the
sense of \cite[\S2]{ENO}, and put
\[
        D=\dim(\C)=\sum_{X\in\Irr\C}|X|^2 .
\]
We write $|X|$ for the positive square root of $|X|^2$. No pivotal
structure is needed to define these numbers.

\begin{theorem}\label{main}
For each simple object $X$ of a fusion category $\C$,
\begin{equation}\label{eq:main}
                   \frac{\dim(\C)^2}{|X|^2}\in\OO .
\end{equation}
Equivalently, $\dim(\C)/|X|\in\OO$. For a pivotal dimension $d_X$
one has $\dim(\C)/d_X\in\OO$.
\end{theorem}

For a finite-dimensional semisimple Hopf algebra $H$ over $\CC$,
the canonical spherical dimensions in $\Rep(H)$ are ordinary degrees
and $D=\dim_\CC H$. Thus Theorem~\ref{main} gives Kaplansky's
conjecture, since $\QQ\cap\OO=\ZZ$.

The adjoint subcategory $\C_{\rm ad}$ is generated by the products
$YY^*$ for $Y$ simple in $\C$. It is the neutral component of the
universal grading of $\C$ by $U(\C)$. Proposition~\ref{grading}
sharpens Theorem~\ref{main} to
\[
       \frac{\dim(\C_{\rm ad})}{|X|}
       =\frac{\dim(\C)}{|U(\C)|\,|X|}\in\OO .
\]

The spherical case of Theorem~\ref{main} is the categorical form of Kaplansky's conjecture
stated in \cite[\S5.1]{Isaacs}. It answers Palcoux's question \cite{MO}
with exponent one. It also implies the $1$-Isaacs conjecture
\cite[Conjecture 5.3]{Isaacs} in the commutative setting of that paper.
Indeed, if $\rho$ is a character of the fusion ring, then $\rho([X])$
is an eigenvalue of an integral fusion matrix. Hence
$D\rho([X])/d_X\in\OO$. For ribbon categories the $0$-Isaacs property
is \cite[Proposition 5.2]{Isaacs}. Monotonicity in the parameter
after Definition~5.1 there gives the $\tfrac12$-Isaacs property,
which implies divisibility by \cite[Proposition 5.4]{Isaacs}.

Let $\N$ be an indecomposable finite semisimple left $\C$-module
category. Its simple objects can be viewed as objects in the
$(1,2)$-block of the multifusion category of $\C$-module endofunctors
of $\C\oplus\N$, with tensor product in diagram order. This defines
$|J|^2$ for $J\in\Irr\N$ by the same two traces as in a fusion category.
The two traces take values in the endomorphism rings of the two simple
units, both canonically $\CC$. We normalize Frobenius--Perron dimensions
as in \cite[\S2.2]{WGT} by
$\sum_{J\in\Irr\N}\FP_\N(J)^2=\FP(\C)$.

\begin{theorem}\label{module}
For every such $\N$ and every $J\in\Irr\N$ one has
\[
             \frac{\dim(\C)^2}{|J|^2}\in\OO.
\]
If $\C$ is pseudo-unitary, then
$\FP(\C)/\FP_\N(J)\in\OO$.
\end{theorem}

The last assertion is the strong Frobenius property of Etingof,
Nikshych and Ostrik \cite[Definition 1.4]{WGT}. They proved it for
weakly group-theoretical categories \cite[Theorem 1.5]{WGT}.
Theorem~\ref{module} answers their Question~1 in \cite[\S11]{WGT}
within the pseudo-unitary class. This includes all weakly integral
categories by \cite[Propositions 8.23--8.24]{ENO}. The question for
arbitrary fusion categories in Frobenius--Perron dimensions remains
open here. We show in Corollary~\ref{equiv} that it is equivalent to
ordinary Frobenius--Perron divisibility for all fusion categories.

\begin{corollary}\label{pseudo}
If a based ring admits a pseudo-unitary fusion categorification,
then the Frobenius--Perron dimension of any basis element divides
that of the ring in $\OO$. If $H$ is a finite-dimensional semisimple
quasi-Hopf algebra over $\CC$ and $V$ is a simple $H$-module, then
$\dim_\CC V$ divides $\dim_\CC H$ in $\ZZ$.
\end{corollary}
\begin{proof}
In a pseudo-unitary categorification the canonical spherical
dimensions are the Frobenius--Perron dimensions, so the first
claim follows directly from Theorem~\ref{main}.
For the second, ordinary vector-space dimension is the positive
character of the representation ring. Its sum of squares on the
simple modules is $\dim_\CC H$ by semisimplicity. Thus the category
is weakly integral and the quotient is a rational algebraic integer.
\end{proof}

\subsection{The subcategory detected by one object}
Write $\langle W\rangle$ for the fusion subcategory generated by the
simple constituents of $W$. Applying Proposition~\ref{grading} inside
$\langle X\rangle$ gives
\[
             \frac{\dim(\langle X\rangle_{\rm ad})}{|X|}\in\OO .
\]
In forming $\langle X\rangle_{\rm ad}$ one uses $YY^*$ for every
simple $Y$ of $\langle X\rangle$. For divisibility, the single
product $XX^*$ suffices. More precisely, we can pass to the smallest
subcategory in the chain
\[
   \D_X=\langle XX^*\rangle
      \subseteq\langle X\rangle_{\rm ad}
      \subseteq\C_{\rm ad}\subseteq\C .
\]
The difficulty is that $X$ need not belong to $\D_X$. We regard it
instead as a simple object in the component of the regular module
category generated by $X$ under the left action of $\D_X$. Its
internal endomorphism object there is still $XX^*$.

For the general statement we also allow the two ends of a simple
object to lie over different summands of the unit. For a
multifusion category $\A$ write $\one=\bigoplus_i\one_i$ as a sum of
simple objects and $\A_{ij}=\one_i\A\one_j$. We allow $i=j$.
The notation $|J|^2$ for a simple object of $\A_{ij}$ refers to the
two-trace definition in \cite[\S2.4]{ENO}.

\begin{samepage}
\begin{theorem}[Local divisibility]\label{local-main}
Let $J$ be simple in $\A_{ij}$ and let $\E$ be a fusion subcategory with
$\D_J=\langle JJ^*\rangle\subseteq\E\subseteq\A_{ii}$. Then
\[
            \frac{\dim(\E)^2}{|J|^2}\in\OO.
\]
If $\E$ has the strong Frobenius property, in particular if $\E$ is
pseudo-unitary, then
\[
            \frac{\FP(\E)}{\sqrt{\FP(JJ^*)}}\in\OO .
\]
\end{theorem}
\end{samepage}

Taking $\A=\C$ and $\E=\D_X$ gives the unconditional divisibility
\begin{equation}\label{eq:intro-local}
                 \frac{\dim(\D_X)}{|X|}\in\OO.
\end{equation}
If $\D_X$ has the strong Frobenius property, then also
$\FP(\D_X)/\FP(X)\in\OO$, since $\FP(XX^*)=\FP(X)^2$.
For a module object
$J$ the product $JJ^*$ in the linking category is the internal
endomorphism object of $J$. We show that $\D_J$ is the least fusion
subcategory over which restriction to the component of $J$ preserves
its normalized Frobenius--Perron dimension. For an integral family
generated by $X$, the quotient using the adjoint subcategory exceeds
the local quotient by a factor of $6^{n-1}$ for every $n\ge2$
(Example~\ref{ex:shift}).

\subsection{Outline of the proof and applications}
Section~\ref{sec:reduction} reduces Theorem~\ref{main} to the spherical
case. We prove this case in Sections~\ref{sec:alg}--\ref{sec:inverse-trace}.
We adapt the method of \cite{K} and prove the ingredients we need
independently of its divisibility theorem. Numbered references to
papers with an arXiv version follow the linked preprints.

The extension beyond Hopf algebras raises two problems. There may
be no fiber functor with which to form the usual Hochschild chains
or to measure the dimensions of filtered vector spaces. Moreover,
even in a spherical category the dimensions used for traces need
not be positive. We work with invariant morphisms throughout the
homological argument. In the norm estimates we separate the two
roles of dimension, using positive weights for the filtrations and
spherical traces for duality.

Two related preprints approach parts of the argument differently.
Sun \cite[Theorem A.1]{Sun} uses symmetric differentials to study
boundedness of braid images at finite places, the subject of
Corollary~\ref{braidall}. Zhao \cite{Zhao} obtains the spherical
divisibility from integrality of ribbon graph evaluations.

\smallskip\noindent
\textit{The estimate to prove.}
Suppose $\C$ is spherical, with simple dimensions $d_X$. Choose
$G$ underlying an object of $\cZ(\C)$ and containing every simple
of $\C$. For bases $(f_a),(g_a)$ of $\End_\C(G)$ dual for the
spherical trace put
\[
               \Omega_G=D\sum_a f_a\bo g_a .
\]
On the tensor square of the multiplicity space of $X$ in $G$ this
acts by $(D/d_X)\,\mathrm{flip}$. At each finite place we seek a
submultiplicative norm for which $\|\Omega_G\|\le1$. This single
estimate bounds every $D/d_X$ at that place. The difficulty is that
the trace pairing we invert to form $\Omega_G$ can degenerate
after reduction. Section~\ref{sec:inverse-trace} contains the final
calculation. It can be read first to see why the partial trace
estimate of Lemma~\ref{partial} is the relevant bound.

\smallskip\noindent
\textit{From braids to norms.}
For a modular category $\M$, Section~\ref{sec:alg} constructs the algebra
$B$ of disk braid coinvariants in $\K=\M\bo\M^{\rev}$. Its multiplication
splits as a bimodule map after localization at points of full support.
Section~\ref{sec:hh} uses this splitting to show that in large
multidegrees the third homology of the Hochschild complex with terms
$\Hom_\K(\one,B^{\tens(n+1)})$ is generated by chains of unit summands
(Proposition~\ref{insertion}). The four-point period vanishes on these
chains, and the pentagon makes it a cocycle. Section~\ref{sec:rigidity}
uses the vanishing of its class to prove that the braid eigenvalues
are algebraic units (Proposition~\ref{braid}). The argument also gives
stable lattices for braid representations in every complex braided
fusion category (Corollary~\ref{braidall}).

For $\M=\cZ(\C)$ we need norms compatible with composition, tensor
product and duality simultaneously. Section~\ref{norms} obtains them
by bounding complete contractions and constructing integral bases for
mixed tensors (Lemmas~\ref{rn} and~\ref{finite-lattices}).
Section~\ref{sec:descent} passes the norms through a dominant central
functor and proves exact multiplicativity on tensor products of maps.

\smallskip\noindent
\textit{From norms to the inverse trace pairing.}
The descended norms control morphisms between images of words.
The diagonal object over which we must take a partial trace may
only be a summand of such an image. To lift a scalar with arbitrarily
small loss, Section~\ref{lifting} compares filtrations on the spaces
$\Hom(i,W)$, weighting determinant valuations by $\FP(i)$
(Lemma~\ref{lift}). These weights make the sizes of the pieces
multiplicative. The trace pairings still use spherical dimensions.
Section~\ref{sec:diagonal} turns the lifting estimate into a partial
trace bound and applies it to the diagonal action. This gives
$\|\Omega_G\|\le1$ and completes the proof in
Section~\ref{sec:inverse-trace}.

\smallskip\noindent
\textit{Consequences.}
Section~\ref{strong} sharpens Theorem~\ref{main} using the universal
grading. A crossed product that exchanges two copies of a linking
category then gives Theorem~\ref{module} for module categories.
Section~\ref{sec:restrict} proves Theorem~\ref{local-main} by applying
the block argument inside a smaller multifusion category.
Section~\ref{sec:comparison} determines when $\D_X$ coincides with
$\langle X\rangle_{\rm ad}$, proves local divisibility independently in
the braided case and shows how large the improvement can be in general.

Ce Shen's work on formalizing the proof in Lean led to several
refinements, including the trace criteria in Proposition~\ref{trace-tests},
the valuation argument in Lemma~\ref{finite-lattices} and the direct
proof in Section~\ref{sec:braided-local}.

The companion paper of Burciu and Palcoux,
\emph{Small indices and conjugacy classes in fusion categories}, develops the results on cosets and indices that appeared in
\href{https://hexagonmath.org/2612.01644v3}{version~3 of this paper}.
The proofs here are independent of that work.

\subsection{Conventions and reduction to the spherical case}\label{sec:reduction}
We omit associativity and unit constraints by coherence and usually
write $UV$ for $U\tens V$. Our left duality maps are
$\ev_X:X^*X\to\one$ and $\coev_X:\one\to XX^*$.
In a pivotal category we use $\evr_X:XX^*\to\one$ and
$\coevr_X:\one\to X^*X$ for the corresponding right duality maps.
The unit is its own dual with evaluation the unitor and coevaluation
its inverse. Section~\ref{norms} specifies the representatives used
in the valuation estimates. For an isomorphism $u:X\to X^{**}$ set
\[
        t_X(u)=\ev_{X^*}(u\tens1_{X^*})\coev_X,\qquad
        |X|^2=t_X(u)t_{X^*}((u^{-1})^*).
\]
For a simple $X$ such an isomorphism exists and its rescaling cancels
in the product \cite[\S2]{ENO}. The squared norm is totally positive
and multiplicative under external tensor products. A pivotal dimension
has absolute value $|X|$ and differs from it by a root of unity
\cite[Proposition 2.9 and Corollary 5.15]{ENO}. In particular
$|X|^2=d_X^2$ in the spherical case. These facts also show that
\eqref{eq:main} implies the pivotal assertion of Theorem~\ref{main}.

We shall use the following elementary observation. If $a,b$ are
algebraic numbers, $a\ne0$, and $ab^n\in\OO$ for every $n\ge1$, then
$b\in\OO$. Indeed, if $b\ne0$, each finite valuation of a number field
containing $a,b$ satisfies $\nu(b)\ge-\nu(a)/n$ for every $n$.

Assume for the moment that $D/d_X\in\OO$ in every spherical fusion
category. Sphericalize $\C^{\bo n}$ once, using
\cite[Remark 3.1, Proposition 5.14 and the proof of Proposition 8.22]{ENO}.
Every simple has two lifts, with opposite dimensions. The square of
either dimension is the original squared norm, since the forgetful
functor preserves the two defining traces. A lift $Y$ of $X^{\bo n}$
therefore satisfies
\[
   \dim(\sph(\C^{\bo n}))=2D^n,\qquad
   d_Y^2=(|X|^2)^n .
\]
Squaring the asserted spherical divisibility gives
$4(D^2/|X|^2)^n\in\OO$ for every $n$. The observation proves
\eqref{eq:main}, including at the primes above two. Integrality of a
square implies integrality of its square roots. It therefore remains
to prove the spherical assertion, which we do in
Section~\ref{sec:diagonal}.

\section{An algebra of disk braid coinvariants}\label{sec:alg}
Let $\K$ be a nondegenerate braided fusion category over $\CC$ with
a balancing twist $\theta$. For our colors take a finite family
of pairwise nonisomorphic simple objects $Q_i$, $i\in I$, satisfying
\[
 Q=\bigoplus_{i\in I}Q_i,\qquad
 \theta_Q=\id_Q,\qquad \FP(Q)^2=\FP(\K).
\]
The case used in Section~\ref{sec:rigidity} is
\[
 \K=\M\bo\M^{\rev},\qquad Q_i=X_i\bo X_i^*
\]
for a modular fusion category $\M$ with simple representatives $X_i$.
Here $\rev$ replaces $c_{U,V}$ by $c_{V,U}^{-1}$ and inverts the twist.
Duality preserves the twist scalars in $\M$, and
$\FP(Q)=\sum_i\FP(X_i)^2=\FP(\M)$.

We work in $\Ind(\K)$, the category of sums of simple objects with
arbitrary multiplicities. Write $[U]=\Hom_\K(\one,U)$, using the
same notation for morphisms in the ind-category. The functor $[-]$
is exact and commutes with direct sums. Ordinary
vector spaces act by taking copies of the tensor unit.

Set
\[
 B=T(Q)/\langle\im(\id_{QQ}-c_{Q,Q})\rangle,\qquad
 R=[B],\qquad T(Q)=\bigoplus_{j\ge0} Q^{\tens j}.
\]
The algebra $B$ is commutative in the braided sense, that is,
$\mu c_{B,B}=\mu$. Naturality puts the ordinary commutative algebra
$R$ in the center of $B$. The projection of $B$ to its unit summand
$R\tens\one$ is $R$-linear, since the action of each $r\in R$ is a
morphism in $\Ind(\K)$.

The multidegree $\beta\in\ZZ_{\ge0}^{I}$ counts occurrences of each
color. We call it the \emph{content} of a word. The piece $B_\beta$
is the quotient of any tensor word of that content by the images of
$b-\id$ for all color-preserving disk braids $b$. Indeed the elementary
braids and their inverses identify all orderings of the word. The
remaining relations are exactly the loops at the chosen ordering.
Every multiplication map $B_\beta B_\gamma\to B_{\beta+\gamma}$ is epic. A full twist
acts trivially on the quotient, so balancing gives
$\theta_{B_\beta}=\id$. Put
\[
                  \bideg=\bigoplus_{\beta_i>0\ \forall i} R_\beta .
\]
A closed point of $\operatorname{Spec} R$ has \emph{full support}
if some homogeneous invariant involving every color survives there,
or equivalently if the point lies outside the zero set $V(\bideg)$
of this ideal. We shall show that $B$ is finite over $R$ and is
locally free and separable on this open set. The argument adapts \cite[\S3]{K}.

\subsection{Finiteness over the unit summands}
For a finite algebra $A$, comparing Frobenius--Perron dimensions
immediately bounds the number of copies of $A$ that embed in $UA$.
We will need this bound when $A$ itself may be infinite. The idea is
to detect the copies by the permutations of their tensor powers.
The next two lemmas apply in any braided fusion category over $\CC$
and its ind-category.

\begin{lemma}\label{freerank}
Let $A$ be a nonzero braided commutative unital algebra and $U$ a
finite object. If $A^{\oplus h}\to UA$ is a monomorphism of right
$A$-modules, then $h\le\FP(U)$.
\end{lemma}
\begin{proof}
Give each right module $(M,\rho)$ the left action $\rho c_{A,M}$.
Braided commutativity makes these bimodules. The free module functor
$F_A(U)=UA$ is monoidal. Its comparison isomorphism
$UA\tens_A VA\to UVA$ is induced by
$(1_{UV}\tens\mu)(1_U\tens c_{A,V}\tens1_A)$, with inverse given by
inserting a unit after $U$. Tensoring over $A$ with a free module
on either side is exact. Indeed $UA\tens_A M\simeq UM$, and
$M\tens_A UA\simeq MU$ by the left module isomorphism $c_{A,U}:AU\to UA$.
Applying the given monomorphism one factor at a time therefore gives
monomorphisms
\[
                 A^{\oplus h^m}\longrightarrow U^m A
                 \qquad (m\ge 1).
\]

Suppose $h>0$. Call the restrictions of the given map to the $h$
unit copies $\one\to UA$ its columns. For two columns $v,u$ write
$v\star u$ for the corresponding column of the tensor square. Then
\[
 v\star u=(1_{UU}\tens\mu)(1_U\tens u\tens1_A)v,\qquad
 (c_{U,U}^{-1}\tens1_A)(v\star u)=u\star v .
\]
For the first equality, move $A$ past $UA$ by naturality at $u$ and
use $\mu c_{A,A}=\mu$. For the second use the hexagon identity and
naturality in the form
\[
 (c_{U,U}^{-1}\tens1_A)(1_U\tens u)
       =(1_U\tens c_{A,U})(u\tens1_U).
\]
Tensor both sides with $1_A$, precompose with $v$ and multiply the
two copies of $A$. On the right this gives the comparison map on
$u\tens v$. Thus each negative
crossing on $U^m$, tensored with $1_A$, interchanges the corresponding
indices on the $h^m$ columns. Any linear relation among braids on $U^m$
restricts to the same relation among these permutations, since the
displayed map is monic and scalar matrices act faithfully on copies
of $A\ne0$. Consequently the algebra generated by the braids on $U^m$
surjects onto the image of $\CC[S_m]$ on $(\CC^h)^{\tens m}$.

The commutant of the permutation action has dimension
$\binom{m+h^2-1}{h^2-1}$, by counting orbits on pairs of words.
If the distinct simple constituents have dimensions $a_\lambda$
and multiplicities $b_\lambda$, the image algebra and its commutant
have dimensions $\sum a_\lambda^2$ and $\sum b_\lambda^2$, respectively.
Cauchy--Schwarz applied to $h^m=\sum a_\lambda b_\lambda$ gives
\[
 \frac{h^{2m}}{\binom{m+h^2-1}{h^2-1}}
       \le \dim_\CC\End(U^m)\le\FP(U)^{2m}.
\]
The upper bound uses $\FP(i)\ge1$ for all simples $i$. Take
$2m$th roots and pass to the limit.
\end{proof}

\begin{lemma}\label{nonunit}
If a nonzero finite object $A$ has an associative epimorphic
multiplication, then $[A]\ne0$. No unit is required.
\end{lemma}
\begin{proof}
In the unitization $D=\one\oplus A$ choose a maximal nilpotent
two-sided ideal $J$. It exists by finite length and lies in $A$ by
augmentation. The quotient $D/J$ has no nonzero nilpotent ideal, since
the inverse image of one would again be nilpotent. Hence $D/J$ is
exact by \cite[Theorem 7.1]{CSZ}. Its right module category is
semisimple since the tensor unit is projective.
The right ideal $A/J$ is nonzero because $A^2=A$. A right module
projection $D/J\to A/J$ is determined by its value at the unit.
That value is nonzero and lifts to $[A]$ by exactness.
\end{proof}

\begin{proposition}\label{finite}
Let $B=\bigoplus_{j\ge0}B_j$ be a braided commutative graded algebra
in $\Ind(\K)$ with $B_0=\one$ generated by a finite $B_1$. Then $R=[B]$ is finitely
generated, and $\Hom_\K(i,B)$ is finite over $R$ for every simple
$i$ of $\K$. In particular this holds for the algebra of disk braid coinvariants
in the total grading.
\end{proposition}
\begin{proof}
Suppose first that $R_{>0}=0$ and $B$ is infinite. Each homogeneous
component is finite and nonzero, and all products $B_i B_j\to B_{i+j}$
are epic. By Zorn's lemma pass to a quotient by a graded ideal maximal
among those leaving an infinite quotient. Indeed a chain of such ideals
leaves a nonzero quotient in every degree, by finite length in that degree.
Continue to denote the quotient by $B$. Exactness preserves the condition
on invariants. Now every nonzero graded right ideal is two-sided by
braided commutativity and contains a tail $B_{\ge t}$.

For some simple $U$ there are nonzero columns $\one\to UB_j$ in
infinitely many degrees, since only finitely many simples can occur
in the $B_j$. Take more than $\FP(U)$ columns in distinct degrees.
Their free extension to a right module map $\bigoplus_j B\to UB$
has nonzero kernel by Lemma~\ref{freerank}. Choose a minimal such
sublist and place the generator of each free summand in the degree
of its column.

Each column separately extends to a monomorphism. Indeed a nonzero
kernel would contain some $B_{\ge t}$. By adjunction the nonzero image $E\subset B_j$
of $U^*\to B_j$ would satisfy $EB_{\ge t}=0$. But $EB$ contains
$B_{\ge u}$ for some $u$, so
$B_{\ge u+t}\subset(EB)B_{\ge t}=0$.

Thus there are at least two summands. By minimality each coordinate
projection embeds the graded kernel onto a nonzero ideal of $B$.
Comparing two such projections gives an isomorphism of ideals
shifting degrees by the difference of the two column degrees. It is
a bimodule map since
a right module map respects the induced left action by naturality.
Both ideals contain tails. After choosing the direction and restricting
in sufficiently high degree we obtain
$T:B_{\ge t}\xrightarrow{\sim} B_{\ge t+h}$ with $t,h>0$.
Regard $T$ as an endomorphism of $B_{\ge t}$ by inclusion of its
image. Then $L=\im(T-\id)$ is a two-sided ideal of the nonunital
algebra $B_{\ge t}$. As an object,
\[
          B_{\ge t}/L\simeq \bigoplus_{j=t}^{t+h-1} B_j ,
\]
by taking the direct limit of the isomorphisms in each residue class
modulo $h$. In particular this quotient is finite, nonzero and has
no invariants. Yet $B_{\ge 2t}$ still surjects onto it, by shifting
each summand forward sufficiently often. Since
$B_{\ge t}B_{\ge t}\to B_{\ge 2t}$ is epic, the quotient has
epimorphic multiplication, contradicting Lemma~\ref{nonunit}.

In general the unit projection shows that $B/R_{>0}B$ has no
positive-degree invariants, so it is finite by the first part.
Choose $t>0$ with $B_t=\sum_{j=1}^t R_j B_{t-j}$. Multiplying by
$B_{n-t}$ gives the same recursion in every degree $n\ge t$.
Thus $B$ is finite over the algebra generated by $R_1,\ldots,R_t$.
Applying the unit projection to the recursion proves finite generation
of $R$.
\end{proof}

\subsection{Fibers at points of full support}
An algebra $A$ in $\K$ is connected if $[A]=\CC\eta_A$ and
\'etale if it is commutative and separable. A right module with
action $\rho:UA\to U$ is local if $\rho c_{A,U}c_{U,A}=\rho$.
For a connected \'etale algebra $E$, the fusion category of local
modules satisfies
\[
 \FP(\K^{\mathrm{loc}}_E)=\frac{\FP(\K)}{\FP(E)^2}\ge1
\]
by \cite[Corollary 3.32]{DMNO}. Equality means that $E$ is
Lagrangian and every local module is a sum of copies of $E$.

We first observe that \emph{every surjection from a connected
commutative algebra $A$ in $\K$ of trivial twist onto a Lagrangian
algebra $E$ is an isomorphism}. Indeed, its kernel $J$ satisfies
$[J]=0$ by connectedness. Let $J^2$ be the image of $JJ$ under
multiplication. The right action of $A$ on $J/J^2$ factors through
$E$. The twists of $J/J^2$ and $E$ are trivial, so naturality of
the twist and balancing make this $E$-module local. By exactness
$[J/J^2]=0$, whence $J/J^2=0$. Thus $JJ\to J$ is epic. If $J\ne0$, Lemma~\ref{nonunit} applied
to this possibly nonunital algebra gives $[J]\ne0$, a contradiction.

\begin{lemma}\label{local}
Let $\mathfrak m$ be a maximal ideal of $R$ of full support, and
write $R'=R_{\mathfrak m}$ and $B'=B_{\mathfrak m}$. The degree-one
map $R'\tens Q\to B'$ is an isomorphism of $R'$-objects.
Multiplication $B'\tens_{R'}B'\to B'$ splits as a bimodule map.
\end{lemma}
\begin{proof}
The fiber $A=B/\mathfrak m B$ is finite by Proposition~\ref{finite}.
It has trivial twist, and the $R$-linear unit projection gives
$[A]=R/\mathfrak m=\CC$. Choose a simple algebra quotient $E$ of
$A$ by taking a maximal proper two-sided ideal. Such a quotient
is exact by \cite[Theorem 7.1]{CSZ}, hence its module category is
semisimple as in Lemma~\ref{nonunit}. It is therefore separable by
\cite[Proposition 2.7]{DMNO}. Since $E$ is commutative and $[-]$
is exact, it is connected \'etale.

An invariant of full content outside $\mathfrak m$ maps to a nonzero
scalar multiple of the unit in $E$. By exactness of $[-]$ it lifts
to an invariant of a tensor word involving every $Q_i$. The map from
this word to $E$ multiplies the images of its letters, so each
$Q_i\to E$ is nonzero. The $Q_i$ are pairwise
nonisomorphic simples, so $Q\to E$ is monic. Now
\[
             \FP(Q)\le\FP(E)\le\sqrt{\FP(\K)}=\FP(Q).
\]
Thus $Q\to E$ is an isomorphism of objects and $E$ is Lagrangian.
The preceding observation gives $A\simeq E$, so the degree-one
map $Q\to A$ is an isomorphism as well.

To lift the isomorphism, apply Nakayama's lemma on multiplicity
spaces. It gives a surjection $g:R'\tens Q\to B'$. Write
$\epsilon:B'\to R'\tens\one$ for the unit projection. On the fiber
the pairing $\epsilon\mu$ is perfect. Indeed its left kernel is a
proper right ideal by associativity and the regular right module
is simple by semisimplicity and connectedness. Pull the pairing back
along $g$ in both slots. Its adjoint
\[
              R'\tens Q\longrightarrow R'\tens Q^*
\]
is an isomorphism modulo $\mathfrak m$ and hence an isomorphism
between the free multiplicity modules over $R'$. Its kernel contains
that of $g$, so $g$ is an isomorphism.

Let $e$ be the inverse copairing over $R'$. Associativity of the pairing
gives $(\mu\tens1)(1\tens e)=(1\tens\mu)(e\tens1)$, so it defines a
bimodule map out of $B'$. Modulo $\mathfrak m$, such copairings commuting
with the two outer actions form a one-dimensional space. Indeed,
the isomorphism $z\mapsto(1\tens\epsilon\mu)(z\tens1)$ takes the
centralizing condition exactly to left $A$-linearity by associativity
and nondegeneracy, and $\End_{A\text{-mod}}(A)=\CC$ by connectedness.
A separability splitting on the fiber shows that multiplication is
nonzero on this line. The reduction of $e$ is nonzero because it
inverts the fiber pairing. Hence $\mu e=u\eta_{B'}$ for some
$u\in R'^\times$, since $[B']=R'$. The bimodule map defined by
$u^{-1}e$ splits multiplication.
\end{proof}

\section{Hochschild chains of invariant morphisms}\label{sec:hh}
Keep the hypotheses of Section~\ref{sec:alg} and choose a pivotal
structure on $\K$. We compare the Hochschild complex on invariant
morphisms into tensor powers of $B$ with the ordinary Hochschild
complex of $R=[B]$. In each degree the latter uses only the
invariants that come from the individual tensor factors. This
distinction is essential when we evaluate periods in
Section~\ref{sec:rigidity}.

For finite objects the pivotal rotation $\rot_{U,V}:[UV]\to[VU]$
is given by
\[
     (1_U\tens g)\coev_U\longmapsto(g\tens1_U)\coevr_U,
             \qquad g:U^*\to V .
\]
The block identities of \cite[Lemma 2.1]{TV} identify
a rotation of a block with the successive rotations of its entries
and give the identity after a full cycle. Thus moving the final
factor to the front amounts to rotating the complementary block.
We write $\rot$ when the two blocks are clear. These maps extend
to ind-objects by direct sums. Tuples below denote ordered
tensor positions in a space of invariants. The invariant morphism
need not factor through invariant morphisms in the separate positions.

Let $C_n(B)=[B^{\tens(n+1)}]$ and set $b_0=0$. For $n\ge1$ put
\[
 \begin{aligned}
 b_n(a_0,\ldots,a_n)
    ={}&\sum_{j=0}^{n-1}(-1)^j(a_0,\ldots,a_ja_{j+1},\ldots,a_n)\\
       &+(-1)^n(a_na_0,a_1,\ldots,a_{n-1}),
 \end{aligned}
\]
where in the last term we first rotate $a_n$ to the front. The coefficient
position is $a_0$. The inclusion $R\tens\one\to B$ gives a map
from the ordinary Hochschild complex of $R$ over $\CC$ to $C_\bullet(B)$.

\begin{proposition}\label{insertion}
For each fixed $n\ge0$, the map induced by insertion of the unit summands
\[
               \HH_n(R/\CC)\longrightarrow H_n(C_\bullet(B))
\]
is surjective in every multidegree $\alpha$ with all coordinates
sufficiently large. In particular this holds in degree three, the
degree needed for the period calculation.
\end{proposition}
\begin{proof}
\emph{The trace functor.}
For a $B$-bimodule $M$ with actions $\lambda,\rho$ define a right
exact functor
\[
 T_B(M)=\operatorname{coker}
 \left([MB]\xrightarrow{\ \rho_*-\lambda_*\circ\rot\ }[M]\right).
\]
Here $\rot$ moves the final $B$ to the front. Centrality makes the
relation stable under the two $R$-actions on $[M]$. They agree on
$T_B(M)$ by taking an invariant last entry in the relation.
On free bimodules there is an isomorphism natural in $V$
\begin{equation}\label{eq:TB}
         T_B(BVB)\simeq[BV],\qquad (a,v,b)\longmapsto(ba,v).
\end{equation}
In fact the two composites on $(a,v,b,d)$ give $((bd)a,v)$ and
$(b(da),v)$ by the block identities. The inverse inserts the unit
at the end, since $(a,v,b)$ and $(ba,v,1)$ are identified by the
relation on $(a,v,1,b)$.

The free bimodules $BVB$ are projective by adjunction and semisimplicity
of $\Ind(\K)$. Applying \eqref{eq:TB} to the two-sided bar resolution
of $B$ gives exactly the faces above. Indeed, represent a chain by
$(a_0,\ldots,a_n,1)$ in its free term. The last bar face puts $a_n$
in the outside right position, so \eqref{eq:TB} rotates it to the
front and multiplies it by $a_0$. This
proves that the differential squares to zero and identifies
$H_n(C_\bullet(B))$ with $(L_nT_B)(B)$. The bar resolution is exact
because inserting a unit contracts its underlying augmented complex.

\emph{Finiteness and localization.}
A bimodule finite on multiplicity spaces over $R^e=R\tens_\CC R$
is a quotient of $BVB$ with $V$ finite, by choosing generators of the
multiplicity spaces. Such a free bimodule is finite over $R^e$ by
Proposition~\ref{finite}, and its kernel is finite by noetherianity.
Beginning with $B$, this gives a resolution by free bimodules with
finite middle object. Equation~\eqref{eq:TB} proves finiteness of the
homology over $R$. On the bar complex the $R$-action is multiplication
on the coefficient slot, so the map in the statement is $R$-linear.

For a maximal ideal $\mathfrak m$ as in Lemma~\ref{local} put
$M'=R'\tens_R M\tens_R R'$. This is exact in $M$ and sends $B$
to $B'$ by centrality. The maps $M\to M'$ and $B\to B'$ respect the
cokernel relations and therefore induce a natural comparison
\[
            R'\tens_R T_B(M)\longrightarrow T_{B'}(M').
\]
When $M=BVB$ we have $M'=B'VB'$, and \eqref{eq:TB} identifies the
comparison with $[BV]_{\mathfrak m}\xrightarrow{\sim}[B'V]$. In
particular it is an isomorphism on the terms of the bar resolution.
The two-sided bar with just its outside actions localized maps to the
bar of $B'$ by localizing each inside slot. These are projective
resolutions of $B'$ and the map lifts the identity, so it is a chain
homotopy equivalence. Applying $T_{B'}$ now identifies the localized
homology with $H_n(C_\bullet(B'))$. The same comparison for $R$
commutes with insertion in each slot. Thus the localization of the map
in the proposition is the insertion for $R'\to B'$.

\emph{Surjectivity on the open set.}
Extend the ordinary bar resolution of $R'$ on both sides to $B'$.
The result has terms
$B'\tens_\CC (R')^{\tens_\CC n}\tens_\CC B'$ and resolves
$B'\tens_{R'}B'$ since $B'$ is free over $R'$. These terms are free
$B'$-bimodules. Inserting the inside slots into the bar of $B'$ lifts
multiplication $B'\tens_{R'}B'\to B'$. This multiplication is split
by Lemma~\ref{local}, so it induces a split surjection on the derived
functors of $T_{B'}$. By \eqref{eq:TB} the source complex after
applying $T_{B'}$ has terms
\[
       [B']\tens_\CC (R')^{\tens_\CC n}
                  =(R')^{\tens_\CC(n+1)}.
\]
The two outside faces use the usual $R'$-actions on $[B']=R'$,
since the middle slots are copies of $\one$. We obtain the ordinary
Hochschild complex of $R'$ and the induced map is precisely insertion.

\emph{The multidegree bound.}
Let $L$ be the finite multigraded cokernel. By the Nullstellensatz
its support lies in $V(\bideg)$, so $\bideg^h L=0$ for some $h\ge1$.
Assume $L\ne0$ and choose finite homogeneous generators $u_j$ for
$R$ as an algebra and $z_\ell$ for $L$ as a module. Suppose that
\[
 \alpha_i>\max_\ell\deg_i z_\ell+(h-1)\sum_j\deg_i u_j
 \qquad(i\in I).
\]
In each term $\prod_j u_j^{a_j}z_\ell$ of degree $\alpha$, the
product of those $u_j$ with $a_j\ge h$ has positive degree in every
coordinate. It belongs to $\bideg$ and its $h$th power divides the
monomial. The term therefore vanishes, proving $L_\alpha=0$.
\end{proof}

\begin{example}\label{ex:content}
A bound on total degree cannot replace the coordinatewise hypothesis
in Proposition~\ref{insertion}. Let $\M$ be the category of $\ZZ/3$-graded
vector spaces with trivial associator, braiding $\zeta^{ij}$ on degrees
$i,j$ and twist $\zeta^{i^2}$, for a primitive cube root $\zeta$.
The double braiding is nondegenerate. Take the diagonal colors in
$\K=\M\bo\M^{\rev}$ with the ribbon pivot. All crossings between the labels
$(i,-i)$ are trivial, so in graded vector spaces we have
\[
     B=\CC[x_0,x_1,x_2],\qquad R=\CC[x_0,x_1^3,x_2^3,x_1x_2].
\]
The invariant complex is the part of the ordinary Hochschild complex
of $B$ of total charge zero, where $x_i$ has charge $i$ modulo three.
For $m\ge1$ and $a=1,2$, put $f=x_0^{m-1}(x_1x_2)^{a-1}$. In
multidegree $(m,a,a)$ the alternating chain
\[
   f\tens\operatorname{Alt}(x_0\tens x_1\tens x_2)
\]
is an invariant cycle by commutativity. Here $\operatorname{Alt}$
is the signed sum over the six permutations. The map
$(b_0,b_1,b_2,b_3)\mapsto b_0\,db_1\wedge db_2\wedge db_3$
kills boundaries by the product rule and sends this cycle to
$6f\,dx_0\wedge dx_1\wedge dx_2\ne0$. On chains from $R$ in these
degrees only the generators $x_0,x_1x_2$ can occur. Their differentials
span a module of rank at most two, so the same map vanishes there.
\end{example}

\section{Rigidity of colored spheres}\label{sec:rigidity}

\begin{proposition}\label{braid}
Let $\M$ be a complex modular fusion category. For a word $Y$ in its
simple objects and a simple $S$, every braid preserving the colors of
$Y$ acts on $\Hom_\M(S,Y)$ with algebraic units as eigenvalues.
\end{proposition}

We adapt the four-point argument of \cite[\S\S3.1, 4]{K}. By adding
stationary strands we may work with sphere blocks in which each color
occurs many times. For these blocks we will prove the vanishing
\eqref{eq:coloredrigidity} and then apply the integrality theorem of
Esnault and Groechenig. The link with Section~\ref{sec:hh} is a period
on the moduli space of four-pointed spheres. Its five-term relation
holds on invariant tensors, so we can use Proposition~\ref{insertion}
without choosing underlying vector spaces for objects of $\K$.

\subsection{Two trace criteria}
We first isolate the arithmetic step. Fix representatives $X_i$ of the
simple classes of a complex ribbon fusion category $\M$. For a word $Y$
in these representatives put
\[
    H_S(Y)=\Hom_\M(S,Y),\qquad H(Y)=H_{\one}(Y).
\]
Write $\rho_Y$ for the braid action on $H(Y)$. A pure braid fixes
each position. A color-preserving braid may permute positions with
the same label.

\begin{proposition}\label{trace-tests}
The following conditions are equivalent for a complex ribbon fusion
category.
\begin{enumerate}
\item Every color-preserving braid acts on every $H_S(Y)$, for $S$
simple, with algebraic units as eigenvalues.
\item There exists $M$ such that $\tr_{\lin}(\rho_Y(b))\in\OO$ for
every pure braid $b$ whenever each $X_i$ occurs at least $M$ times in $Y$.
\item Under the same quantifiers as in \textup{(2)},
$\tr_{\lin}(\operatorname{Ad}\rho_Y(b))\in\OO$, where
$\operatorname{Ad}A$ acts on all of $\End_\CC H(Y)$ by $T\mapsto ATA^{-1}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $A$ be an invertible complex matrix of positive size with
$\tr_{\lin}(A^n)\in\OO$ for every nonzero integer $n$.
Newton's identities give algebraic characteristic coefficients.
For the distinct eigenvalues $\alpha_1,\ldots,\alpha_r$ with
multiplicities $m_i$, we have
\[
  \bigl(\tr_{\lin}(A^{n+j})\bigr)_{0\le j<r}
      =(\alpha_i^j)_{j,i}\,(m_i\alpha_i^n)_{1\le i\le r}
      \qquad(n\ge1).
\]
At each finite place of a splitting field the fixed inverse Vandermonde
matrix bounds $|m_i\alpha_i^n|$ independently of $n$. Taking $n$th
roots gives $|\alpha_i|\le1$. Applying this to $A^{-1}$ gives equality.
Thus the eigenvalues are algebraic units.

For a pure braid $b$ on a word meeting the threshold, put $A=\rho_Y(b)$.
Every power of $b$ is pure. Hence (2) gives the assertion on $H(Y)$
directly. Under (3) we obtain instead that all eigenvalues
$\alpha_i/\alpha_j$ of $\operatorname{Ad}A$ are units, as is seen by
triangularizing $A$. Here we list the $\alpha_i$ with multiplicity.
The determinant of $A$ has finite order. Indeed the pure braid group
is generated by conjugates of squares of elementary crossings.
On the intervening ordering of the labels a double crossing on $U,V$
is $\theta_{UV}(\theta_U^{-1}\tens\theta_V^{-1})$, of finite order
by \cite[Proposition 6.7(ii)]{DGNO}. Transport back to the original
ordering preserves its determinant. For $d=\dim_\CC H(Y)>0$ it follows that
\[
              \alpha_i^d=\det(A)\prod_{j=1}^d(\alpha_i/\alpha_j)
\]
is a unit, as is $\alpha_i$. The zero block requires no argument.

For arbitrary $Y$ and $S$ identify $H_S(Y)$ with $H(YS^*)$.
Append stationary pairs $X_iX_i^*$ until every count reaches $M$,
using our fixed representatives for the duals. The unit splits off
each pair, so the original block is a direct summand equivariantly
for color-preserving braids on $Y$ supported in a subdisk disjoint
from the added strands.
A positive power of each such braid is pure. This proves (1) since
a complex number with a positive power in $\OO^\times$ belongs to
$\OO^\times$. Conversely (1) gives both trace conditions by summing
the eigenvalues or their pairwise ratios.
\end{proof}

\subsection{Blocks and canonical forms}
We now specialize to the modular category $\M$ of
Proposition~\ref{braid} and the diagonal colors $Q_i=X_i\bo X_i^*$
in $\K=\M\bo\M^{\rev}$ of Section~\ref{sec:alg}. We use the ribbon
pivotal structure.

Choose $r$ divisible by the orders of the twists of all simples of $\M$,
which are finite by \cite[Proposition 6.7(ii)]{DGNO}. The same $r$ works
for $\K=\M\bo\M^{\rev}$. For a content $\alpha$ of size $n\ge3$, choose
an ordering $i_1,\ldots,i_n$ of its colors and put
\[
 V=\Hom_\M(\one,X_{i_1}\cdots X_{i_n}),\qquad
 W=[Q_{i_1}\cdots Q_{i_n}].
\]
Let $\Gamma_\alpha$ be the mapping class group of the sphere with these
markings and nonzero tangent vectors, allowing permutations within each
color. Write $\Gamma_\alpha[r]$ for its quotient by the normal subgroup
generated by $T^r$ for every Dehn twist or individual frame rotation $T$.

We use the genus-zero modular functor of a ribbon fusion category
\cite[\S2, in particular Theorem 2.17]{GS}. It gives honest actions on
the two blocks, with the displayed coordinates obtained by putting the
markings in a disk. A rotation acts by the label twist, and a twist on a
separating circle acts by the twist on the enclosed tensor product, by
balancing. Thus the actions factor through $\Gamma_\alpha[r]$. Moreover
\begin{equation}\label{eq:doubleblock}
 W\simeq V\tens V^\vee=\End_\CC(V)\simeq W^\vee
\end{equation}
equivariantly, with conjugation on the endomorphisms. Indeed, composition
identifies $V^\vee$ with $\Hom_\M(X_{i_1}\cdots X_{i_n},\one)$.
Dualizing gives the block of the dual labels in reverse order.
An elementary crossing acts contragrediently by precomposition with
its inverse. On the reversed list this gives the crossing
\[
 (c_{X,Y}^{-1})^*=c_{X^*,Y^*}^{-1}
       =c^{\rev}_{Y^*,X^*}:Y^*X^*\longrightarrow X^*Y^*.
\]
The half twist in $\M^{\rev}$ restores the order and conjugates
the crossing at $n-j$ to that at $j$ in the braid groupoid. Rotations also
have the required inverse action. This checks equivariance since a mapping
class can be represented fixing an auxiliary disk disjoint from the marks,
so disk braids and rotations suffice. The last isomorphism uses the
ordinary trace pairing on endomorphisms.

For $s\ge3$ let $\mathfrak X_s$ be the smooth proper stack over the
ordered moduli space $\overline M_{0,s}$ obtained by taking $r$th roots
of the boundary divisors and of the tangent lines at all marks.
Locally a smoothing coordinate $q$ is replaced by $u$ with $u^r=q$,
retaining the action of $\mu_r$. Each marking root gives a further
$\mu_r$-gerbe. The fundamental group is the ordered framed sphere group
modulo the same power relations \cite[Remarks 2.3 and 2.5]{GS}. For
$s=n$ it is exactly the ordered subgroup of $\Gamma_\alpha[r]$, since the
family of relations in the ordered group is stable under conjugation by
the colored group. The blocks are semisimple on the ordered group by
\cite[Theorem 1.1]{GS}. They are therefore semisimple on the colored
group as well, by averaging equivariant projections over the finite quotient.

Our immediate goal is
\begin{equation}\label{eq:coloredrigidity}
 H^1(\Gamma_\alpha[r],W^\vee)=0
 \quad\text{if every $\alpha_i$ is sufficiently large}.
\end{equation}
Assume henceforth that $n\ge5$ and $\alpha$ satisfies the bound in
Proposition~\ref{insertion} for homological degree three. Restriction
to the ordered subgroup is injective by transfer over $\CC$, and
degree-one cohomology with local coefficients agrees with that
of the fundamental group. We may therefore work with the restricted class
on $\mathfrak X_n$, retaining its equivariance under
$P=\prod_i\mathfrak S_{\alpha_i}$.

We recall precisely the Hodge-theoretic input. The stacks $\mathfrak X_s$
and their products are K\"ahler, as their coarse spaces are projective.
For a semisimple local system $E$ on a smooth proper K\"ahler algebraic
Deligne--Mumford stack $X$, Godfard gives a canonical section
\[
          s_E:H^1(X,E)\longrightarrow Z^1_{\mathrm{dR}}(X,E)
\]
of the class map \cite[Theorem 4.27 and Remark 5.4]{GR}. Algebraic
pullback preserves semisimplicity and commutes with $s_E$. The
construction is natural under flat isomorphisms and direct sums, hence
under every morphism of local systems $L:E\to E'$ by applying the
automorphism $(x,y)\mapsto(x,y+Lx)$ of $E\oplus E'$. We call the forms
in the image of this section \emph{canonical}. In particular a canonical
form whose class is zero vanishes identically. Let $\omega$ be the
canonical representative of our restricted class. It is $P$-equivariant.

For an algebraic map $f:A\times D\to\mathfrak X_n$ from such a product
write $f_d=f|_{A\times\{d\}}$. If a path in $D$ joins $d$ to $d'$,
transport in that path identifies $f_d^*\omega$ with $f_{d'}^*\omega$.
Indeed the two classes agree by homotopy with local coefficients.
Functoriality and uniqueness of the canonical representative give
equality of the forms under the resulting flat identification. This
applies to inertia loops as well as to paths closed by a permutation
of equal colors, in the latter case using equivariance
\cite[Lemma 4.1]{K}.

\subsection{Restriction to a central component}
Split the markings into $t=4$ or $5$ ordered lists of nonzero contents
$\beta_j$ and lengths $h_j$. Write $U_j$ for the word of $Q$-labels in
list $j$. Attach the lists at the marks of a varying central sphere,
leaving singletons in place. This gives the clutching map
\[
 f:\mathfrak X_t\times
       \prod_{h_j\ge2}\mathfrak X_{h_j+1}\longrightarrow\mathfrak X_n .
\]
For a new node use the tensor product of the two branch tangent roots,
with zero section. Indeed the normal line to the nodal divisor in the
chart $zw=q$ is the tensor product of the two branch tangent lines.
All other roots are retained. This description
also proves compatibility with successive attachments on a tree.

\begin{lemma}\label{lem:diskperiod}
In the central variable $f_d^*\omega$ is the image under $p^\vee$
of a unique one-form with coefficients in
$[B_{\beta_1}\cdots B_{\beta_t}]^\vee$, where
\[
 p:[U_1\cdots U_t]\longrightarrow
          [B_{\beta_1}\cdots B_{\beta_t}].
\]
The resulting form is canonical. In disk coordinates it depends only on
the ordered contents, even if the attached curves are specialized to trees.
Changing the cut in the cyclic order acts on the quotient block by
pivotal rotation.
\end{lemma}
\begin{proof}
We detail the transport used in \cite[\S4.2, Lemma 4.2]{K}. Choose collars
at all attachments and smooth the nodes toward the given cyclic order.
We compute the fiber on the uncut sphere with all $n$ markings, as
$[U_1\cdots U_t]$. To compute monodromy on each factor it suffices to
consider motions of smooth framed spheres, since their fundamental
groups surject onto the corresponding root stack groups. Along such
a path use the two branch frames to specify a smoothing direction
at each attachment, lifting to the root chart with the prescribed
endpoint identifications. The collars can be chosen uniformly small
on a compact path. Changes of coordinate germs with fixed derivative
are immaterial, since after shrinking they can be interpolated with
their linear parts.

In the chart $zw=q=u^r$, radial contraction $u\mapsto \tau u$,
$0\le\tau\le1$, commutes with $\mu_r$. Thus it gives a homotopy
from the smoothed path to the nodal path respecting the endpoint
identifications, including those induced by inertia. For instance a
turn of one branch frame winds $q$ once, so the lift returns with
$u$ multiplied by $\exp(2\pi\mathrm i/r)$. This is exactly the
inertia of the new node. The same comparison holds simultaneously
at several nodes by taking products of these charts.

A motion of the central marks carries whole disks. By the hexagon and
balancing it acts by crossings and twists of the words $U_j$. Motions
inside a disk act on that word alone. To realize a braid on a list, move
the points in a disk on the attached sphere with its attaching mark at
infinity and with its frame fixed, then use the endpoint permutation.
This gives the prescribed motion after smoothing. A full turn of the disk
can also be read on the attaching frame. In particular for a list of
length two the full twist is present even though the component has no
moduli. The exchange of equal labels comes from the actual half braid
with its endpoint permutation. Changes of leaf frames act trivially
because $\theta_{Q_i}=\id$.

The slice comparison thus fixes $f_d^*\omega$ under every
color-preserving disk braid in each list. The kernel of $U_j\to B_{\beta_j}$
is the sum of the images of these braid differences. A finite sum
suffices by finite length. Tensoring and $[-]$ are exact, so $p$ is
onto and $\ker p$ is the sum of the images of the corresponding
differences on $[U_1\cdots U_t]$. The covectors of $f_d^*\omega$
annihilate these images and hence factor uniquely through $p$.

In the central variable $p$ is a map of local systems, by naturality
of the block crossings and twists. For the same reason sections of
the individual quotients in $\K$ induce a flat section $s$ of $p$
on the central factor. The descended form is $s^\vee f_d^*\omega$,
hence canonical. Transport in the other factors now
allows arbitrary specializations. Choices of paths and of the order within
a list differ by the braid identifications defining $B_{\beta_j}$,
and node twists at these attachments act trivially on $B_{\beta_j}$.
Finally, assignments of the original markings to the same ordered color
lists are related by $P$.

To change the starting point of the cyclic order, move the cut past
one disk. This carries its label $U=B_{\beta_j}$ past the product
$V$ of the other labels by a block crossing on $[UV]$.
To compare the crossing with pivotal rotation,
write a column as $(1_U\tens g)\coev_U$ for $g:U^*\to V$. Naturality
reduces the comparison to $c_{U,U^*}\coev_U$ and $\coevr_U$, which
differ by a single twist on the $U$-strand by the ribbon identity.
Since $\theta_U=\id$, the two columns agree. The opposite crossing
gives the same map, by the inverse ribbon identity. Changes of the
individual disk frames likewise have trivial action on the quotients.
\end{proof}

\subsection{Periods on the interval and the pentagon}
Letters in a chain denote its slots, with concatenation meaning
multiplication on those slots. All identities below are identities of
functionals on the whole invariant space, including tensors that do not
decompose into invariant factors. For four nonempty contents of sum
$\alpha$ use the cyclic order $(a,b,c,e)$ and coordinates
$(0,x,1,\infty)$. Put the cut immediately before $e$. In the
parallel trivialization on $0<x<1$, let $\xi(e,a,b,c)$ denote
the integral of the descended form from $0$ to $1$. Local primitives
in the root charts give the limits at the endpoints. The partitions there are
$ab\mid ce$ and $bc\mid ea$, respectively. Extend $\xi$ by zero for
an empty slot or a different total content.

\begin{lemma}\label{lem:chainperiod}
The functional $\xi$ on $C_3(B)$ annihilates $b_4C_4(B)$ and the image
of $C_3(R)$.
\end{lemma}
\begin{proof}
We first compare the periods for consecutive choices of the cut.
Keep the original leaves and their grouping fixed. For $0<x<1$
change the coordinate of the central component by
\[
        z\longmapsto\frac{z-x}{z},\qquad
        (x,1,\infty,0)\longmapsto(0,1-x,1,\infty).
\]
The transformation has determinant $x>0$, so it preserves the cyclic
order of the disks. It presents the same family with central labels
$(b,c,e,a)$ and parameter $1-x$. The new cut is immediately before
$a$. By Lemma~\ref{lem:diskperiod} the two parallel trivializations
are identified by moving the first slot $e$ to the end by pivotal
rotation. The interval parameter reverses, so
\begin{equation}\label{eq:cyclic-period}
             \xi(a,b,c,e)\circ\rot=-\xi(e,a,b,c).
\end{equation}
The comparison on the open interval passes to the endpoint limits.
It involves no permutation of the original markings and therefore
applies even when the four contents are distinct.

For five nonempty slots take the chamber
$(a,b,c,d,e)=(0,u,v,1,\infty)$, $0<u<v<1$. Its stable closure is a
pentagon, with the two triple collisions at $(0,0)$ and $(1,1)$ resolved.
Trivialize from the interior. At each face choose a smoothing
coordinate positive on the chamber and take its positive real root.
Changes of inward parameters multiply them by positive units, so these
lifts agree in product charts at the corners. The closed form has a
primitive on the interior. Local primitives in the root charts extend
it continuously to the edges and corners.
This compares the two paths without differentiating a root at zero.

On the $ab$ edge the five-point attachment specializes to the four-point
attachment with a three-point component joining $a,b$. The two forms pull
back to the same form on the original block by tree compatibility and
Lemma~\ref{lem:diskperiod}. The map to the four disk quotients is the map
to the five quotients followed by multiplication of $a,b$, since both
concatenate the original lists before taking coinvariants. Surjectivity
of the latter quotient gives the same identity of forms on the five slots.
In particular any ambiguity at the new seam disappears after multiplication
into $B_{\beta_a+\beta_b}$. The same argument applies on the other
edges, using pivotal rotation when the pair straddles the cut.

To fix the signs, consider the two paths from $(((ab)c)d)$ to
$(a(b(cd)))$. They pass through the following vertices, with $e$
serving as the output throughout.
\[
\begin{aligned}
 (((ab)c)d)&\longrightarrow ((a(bc))d)
       \longrightarrow (a((bc)d))\longrightarrow (a(b(cd))),\\
 (((ab)c)d)&\longrightarrow ((ab)(cd))
       \longrightarrow (a(b(cd))).
\end{aligned}
\]
The first path keeps the pairs $de,bc,ea$ fixed in turn. Its first
edge goes from $ab\mid c(de)$ to $bc\mid (de)a$ and contributes
$\xi(de,a,b,c)$, with $d$ rotated to the front. Its last edge goes
from $bc\mid d(ea)$ to $cd\mid(ea)b$ and contributes $\xi(ea,b,c,d)$.
On the second path the fixed pairs are $ab,cd$. Equating the two
integrals in the common trivialization gives
\[
\begin{split}
0={}&\xi(ea,b,c,d)-\xi(e,ab,c,d)+\xi(e,a,bc,d)\\
   &-\xi(e,a,b,cd)+\xi(de,a,b,c).
\end{split}
\]
This is $\xi b_4=0$. If exactly one of $a,b,c,d$ is empty and $e$ is
nonempty, the two possible contributions cancel. For $e$ empty the
cancellation is precisely \eqref{eq:cyclic-period}. With two or more
empty slots every term vanishes.
This proves the invariant version of \cite[Lemma 4.3]{K}.

Inserting four copies of the tensor unit by maps $\one\to B_{\beta_j}$
gives a flat map from a constant system. Its dual takes the canonical
form to zero, since $H^1(\mathfrak X_4,\CC)=0$ by finite inertia and
coarse space $\mathbb P^1$. This proves the second assertion.
\end{proof}

\subsection{Vanishing on the moduli stack}
By Proposition~\ref{insertion} every cycle of content $\alpha$ in
$C_3(B)$ differs from a cycle in the image of $C_3(R)$ by a boundary.
Lemma~\ref{lem:chainperiod} therefore shows that $\xi$ vanishes on
$\ker b_3$. Hence $\xi=\phi b_3$ for some functional $\phi$ on
$C_2(B)$, obtained by extending a functional from $\im b_3$.
In interval coordinates this reads $\xi=P_1-P_0$, where
\[
 P_1=\phi(ea,b,c)+\phi(e,a,bc),\qquad
 P_0=\phi(e,ab,c)+\phi(ce,a,b).
\]
Each summand of $P_i$ multiplies one of the pairs defining the
partition at endpoint $i$. Inertia acts there by the twist of
either pair. Indeed for the two sides $U,V$ of the partition,
the identification $[UV]\simeq\Hom(U^*,V)$ carries the two twist
actions to $g\mapsto g\theta_U^*$ and $g\mapsto\theta_V g$.
These agree by the ribbon identity and naturality. The twist on
a pair can be nontrivial, but
\[
    \mu\theta_{B_\beta B_\gamma}
      =\theta_{B_{\beta+\gamma}}\mu=\mu .
\]
Thus the endpoint inertia fixes $P_i$.

For a path $\gamma$ let $T_\gamma$ be inverse parallel transport
on the dual block and $b(\gamma)$ the integral of the descended form
in the starting fiber. For $\gamma$ followed by $\eta$ we have
$b(\gamma\eta)=b(\gamma)+T_\gamma b(\eta)$. This defines affine
transport $z\mapsto T_\gamma z+b(\gamma)$ from the terminal fiber
to the initial one. In the interval trivialization the path from
$0$ to $1$ gives $z\mapsto z+\xi$. Let $T_0,T_1$ denote the inverse
transports for the two endpoint inertia generators. The inertia
paths themselves are constant in the root charts. Basing both loops
at $0$, using the interval to reach $1$, gives the two affine maps
\[
       z\longmapsto T_0z,\qquad z\longmapsto \xi+T_1(z-\xi).
\]
Both fix $-P_0$, since $T_0P_0=P_0$ and
$T_1(\xi+P_0)=T_1P_1=P_1$. The loops generate modulo marking rotations
by the description as the three-point root stack of $\mathbb P^1$
with additional marking gerbes. Those rotations act trivially and
contribute no periods. A common fixed point means the cocycle is a
coboundary. Canonicity now gives vanishing of the form itself, hence
of $\omega$ on every four-point slice.

To pass to $\mathfrak X_n$ we use \cite[Corollary 5.5(3)]{GR}, as in
\cite[Theorem 4.5]{K}. For $s\ge5$ the dimension $s-3$ is at least two,
so $H^1$ with semisimple coefficients injects into the cohomology of
the normalized full boundary. Each component is covered by a clutching
map from $\mathfrak X_a\times\mathfrak X_b$, where $a+b=s+2$ and
$a,b\ge3$. There is no branch exchange for ordered markings. This map
to the component is a $\mu_r$-gerbe, since the product of the two branch
roots is prescribed and their relative automorphisms are
$(\zeta,\zeta^{-1})$. Pullback is injective by Leray over $\CC$.
On the product it suffices to test the two slices obtained by fixing
a trivalent tree in either factor. If their classes vanish, canonicity
and the slice comparison give vanishing on every slice, hence on the
product because the two tangent directions span. Repeating with the
smaller factors reduces to trees with a single four-valent vertex,
as $\mathfrak X_3$ has finite fundamental group. Each such tree gives
one of the slices just treated. This proves \eqref{eq:coloredrigidity}.

\subsection{From rigidity to integrality}
\begin{proof}[Proof of Proposition~\ref{braid}]
Following \cite[Proposition 4.6]{K}, we realize the colored group as
the fundamental group of a smooth variety. This allows us to check
the hypotheses of \cite[Theorem 1.1]{EG} for the individual
constituents of the sphere block.
Let $F\to M_{0,n}$ be the bundle of nonzero tangent vectors at the
ordered markings. The quotient stack $[F/P]$ has fundamental group
$\Gamma_\alpha$. To remove stabilizers, form the smooth connected
quasiprojective variety
\[
 Z=(F\times\mathrm{SL}_{n+1}(\CC))/P ,
\]
where $P$ acts on the second factor by left multiplication by
permutation matrices augmented by the sign character. This action
is free. The map $Z\to[F/P]$ has connected and simply connected
fiber $\mathrm{SL}_{n+1}(\CC)$, so $\pi_1(Z)=\Gamma_\alpha$.

Let $L$ be any irreducible constituent of
$V$. Its determinant has finite image, since the ordered subgroup has
finite index and is generated by twists and rotations of order dividing
$r$ in this representation. By semisimplicity and \eqref{eq:doubleblock},
the traceless endomorphisms $E=\End_0(L)$ form a direct summand of
$W^\vee$. Consequently $H^1(\Gamma_\alpha[r],E)=0$.

Choose a smooth projective compactification $j:Z\hookrightarrow\bar Z$
with simple normal crossings boundary. To check local monodromy take
a transverse algebraic curve at a general point of a boundary divisor.
After finite base change its punctured germ lifts to the ordered
cover. The projection to $M_{0,n}$ has a stable limit in
$\overline M_{0,n}$. In normal crossings coordinates about this limit,
each smoothing parameter winds a number of times equal to its order
of vanishing. The resulting monodromy is a product of powers of twists
about disjoint vanishing cycles. The frames add rotations given by
their orders in local trivializations of the tangent lines, and the
special linear factor contributes nothing. These commuting operators
have order dividing $r$, so even before base change the monodromy
has finite order.

We check the cohomological rigidity hypothesis of \cite[Theorem 1.1]{EG}.
By finite local monodromy, the unshifted middle extension satisfies
$j_{!*}E=j_*E$ \cite[Remark 2.4]{EG}. Indeed, in a normal crossings
chart the commuting finite monodromies split simultaneously into
characters. The assertion follows by taking products of the
one-variable extensions, constant for a trivial character and zero
at the origin otherwise.
Leray embeds $H^1(\bar Z,j_*E)$ in $H^1(Z,E)$
with image in the kernel of the map to $H^0(\bar Z,R^1j_*E)$.
In particular such classes restrict trivially to sufficiently small
punctured neighborhoods, even at crossings.

We now show that each class in this image comes from
$H^1(\Gamma_\alpha[r],E)$. Each frame rotation is realized by scaling
one frame on an algebraic punctured curve. For a twist separating
two sets of at least two marks, take a transverse curve to the
corresponding one-node divisor of $\overline M_{0,n}$, with nonvanishing
frames extending across the node degeneration. This realizes the twist
without extra rotations. Conjugation by the ordered group gives all
curves with that partition, by identifying the two labeled cut spheres.
The twists about single marks are frame rotations.
In both constructions hold the special linear coordinate fixed and project
to $Z$. Properness extends each curve to $\bar Z$ at the missing point.
Its small loop therefore has trivial restriction of the class, whether
the limit lies on the boundary or in $Z$. For a representing cocycle
$b$ this means
\[
 b(T)\in(T-1)E,\qquad b(T^r)=(1+T+\cdots+T^{r-1})b(T)=0
\]
for every twist or rotation $T$. The powers act trivially on $E$, so
$b$ vanishes on their normal closure by the cocycle identity. It
descends to $\Gamma_\alpha[r]$ and is a coboundary. This proves
$H^1(\bar Z,j_{!*}E)=0$. Esnault--Groechenig now give an integral lattice
for $L$. Summing the ordinary traces over the constituents with
multiplicities gives integral traces on $V$ for all pure disk braids
as soon as every color count meets the chosen bound.
Proposition~\ref{trace-tests} proves the assertion.

\end{proof}

\subsection{Integral braid representations}\label{sec:integralbraids}
A complex representation is called integral if, up to isomorphism,
it is obtained from a representation on a finite projective module
over the ring of integers of a number field by extension of scalars.

\begin{corollary}\label{braidall}
Let $\mathcal R$ be a complex braided fusion category. There is a
number field $K$ over which $\mathcal R$ has a split form with the
following property. For each tensor word $Y$ in objects of $\mathcal R$ and each simple $S$,
the color-preserving braid group on $Y$ preserves a full
$\mathcal O_K$-lattice in $\Hom_{\mathcal R}(S,Y)$ in this form.
\end{corollary}
\begin{proof}
By \cite[Theorem 2.30 and the discussion following it]{ENO} choose
a split form of the fusion category over a number field. There are
only finitely many braidings \cite[Remark 2.33]{ENO}. Their matrices
on pairs of simples solve a finite system of polynomial equations
over this field, with inverse matrices included. Thus they are algebraic.
Enlarge the field to $K$ to include the given braiding.

We will use the following observation. Suppose that a representation
over $K$ embeds over $\CC$ into an integral representation defined
over a number field $L$. The intertwining equations are linear over
the compositum $KL$. Finitely many suffice because the space of
linear maps is finite-dimensional. A maximal minor is nonzero at
the given embedding, so it is nonzero at some $KL$-point of the
solution space since $KL$ is infinite. Pull back the
extended lattice and intersect with the original $K$-space. This is
a full lattice, since the extended lattice lies between two nonzero
scalar multiples of the standard lattice and denominators can be
cleared by rational integers. It is projective over the Dedekind
domain $\mathcal O_K$.

For simple input colors in a modular category the enlarged sphere block
of Proposition~\ref{braid} is integral by semisimplicity and
Esnault--Groechenig. Restrict along the subdisk inclusion of
braid groups used in Proposition~\ref{trace-tests}.
The inclusion obtained by inserting dual pairs is equivariant for the
whole color-preserving group of the original word. This proves the
required embedding.

For braided $\mathcal R$, the braiding lifts to its sphericalization
\cite[\S3.4]{O}. Indeed double duality is braided, so naturality
makes each crossing intertwine the chosen maps to the double dual.
The sphericalization embeds by its braiding as a full braided
subcategory of its Drinfeld center, which is modular
\cite[Theorem 10.3]{TV}. Choose one lift consistently for each simple
input color, giving $\widetilde Y$. Under the forgetful functor
\[
 \bigoplus_{\epsilon=\pm}
 \Hom_{\sph(\mathcal R)}(S^\epsilon,\widetilde Y)
            \longrightarrow \Hom_{\mathcal R}(S,Y)
\]
is an isomorphism by decomposing $\widetilde Y$ into simples.
It intertwines the color-preserving braids. The modular case puts
each summand inside an integral representation. The observation
therefore applies to the original $K$-space.

For arbitrary input objects, restrict first to pure braids. By
naturality, decomposing the inputs into simples gives a direct sum
of simple-color representations of the pure braid group. Take the
sum of the resulting lattices, then the sum of its translates over
the finitely many cosets of the pure braid group. This gives the
required lattice over the same $K$.
\end{proof}

\section{Norms in the Drinfeld center}\label{norms}
We now return to a spherical fusion category $\C$ with $D=\dim(\C)$
and put $\M=\cZ(\C)$. This is a modular category with its induced
spherical structure and $\dim(\M)=D^2$ \cite[Theorem 10.3]{TV}.
Corollary~\ref{braidall} gives lattices separately for each braid
representation. For divisibility we need compatible bounds for
composition and tensor product across all word lengths, with a
uniform error for the inverse trace pairing. We shall obtain the
same bound $2\nu D$ for every pair of words at a finite place $\nu$.
It arises from the denominator of the projector onto the unit
isotypic part in a modular category of dimension $D^2$.

\subsection{Scalar extension and normalized dualities}
It suffices to prove the spherical assertion over $\overline{\QQ}$.
Indeed the given dimensions are algebraic integers, since a dimension
character takes values among the eigenvalues of integral fusion
matrices. Choose bases for the fusion spaces. The finitely many
coherence, inverse, duality and pivotal equations are polynomial,
as are the equations prescribing both traces of each simple identity.
A solution over $\CC$ gives one over $\overline{\QQ}$ by the
Nullstellensatz. The resulting category has the same fusion rules and
dimensions, which is all that the assertion requires. We form its
center over $\overline{\QQ}$. Both categories are split, and extending
their scalars preserves the modularity of the center and the dominance
of its central forgetful functor. In particular, after embedding into
$\CC$ we may apply Proposition~\ref{braid} to the center. One can also
use the field-of-definition result of \cite[\S2.7]{ENO}.

Fix an extension of a rational $p$-adic valuation to $\overline{\QQ}$,
normalized by $\nu(p)=1$, and take an embedding into
$k=\overline{\QQ_p}$ inducing it. We put $\nu(0)=+\infty$. We use
the same notation for the categories and their scalar extensions.
We choose the following ribbon data over $\overline{\QQ}$, before
either embedding.

Work in the equivalent category of tensor words in chosen nonunit simple
representatives, with finite direct sums allowed. Morphisms are the
morphisms between their values in $\M$, and concatenation uses the
coherence isomorphisms of $\M$. We retain the word presentations.
The empty word is the strict unit and its own dual. Its two
evaluations, two coevaluations and pivotal map are identities.
In the original category this means using the unitor
$\one\one\to\one$ and its inverse for the caps and cups at $\one$.

For precision, write $X^\vee$ for the initial dual and $j_X$ for the
initial pivotal map. For each simple representative $X$, take the
representative $X^*$ of the dual label and an isomorphism
$i_X:X^*\to X^\vee$. At the unit use the canonical identification
specified above. In each pair of distinct dual labels choose one
representative $X$ and take $X^\vee$ as the other representative
$X^*$. Set $i_X=\id$ and $i_{X^*}=j_X$. For a self-dual nonunit
label choose any such $i_X$. Transport the left cap and cup by
inserting $i_X$ and $i_X^{-1}$, respectively. The transported pivotal
map on $X$ is
\[
                j'_X=i_{X^*}^{-1}i_X^\vee j_X .
\]
Use the corresponding right duality maps. Dualize words by reversing
the order and nesting the cups and caps. These choices transport the
ribbon structure and preserve both traces, hence all dimensions and
squared norms. In what follows structural maps always refer to these
choices.

The normalization at the unit matters for the contraction argument. In vector spaces one can
multiply the evaluation at $\one$ by $p$ and its coevaluation by
$p^{-1}$ and transport the pivotal structure. The dimension remains
one, but the trace of $\lambda_{\one}\coev_{\one}$ is then $p^{-1}$,
where $\lambda$ denotes the left unitor. Thus this unitor and
coevaluation cannot both be integral with an integral trace pairing.

\subsection{Norm conventions}
An additive norm $r$ on a finite-dimensional vector space takes
values in $\RR\cup\{+\infty\}$ and satisfies
\[
 r(x)=+\infty\ \Longleftrightarrow\ x=0,\qquad
 r(ax)=\nu(a)+r(x),\qquad r(x+y)\ge\min\{r(x),r(y)\}.
\]
We require its difference from the minimum coordinate valuation in
a fixed basis to be bounded on nonzero vectors. The corresponding
multiplicative norm is $p^{-r(x)}$. A basis is orthonormal if $r$
is the minimum coordinate valuation in that basis. For tensors of
vectors we use the projective tensor norm, given by the supremum,
over expressions as sums of pure tensors, of the minimum of the sums
of factor values. In orthonormal bases this is the coordinate norm
of the tensor product basis. A multilinear operation is integral if
the value of its output is at least the sum of the input values.
Here several outputs form a tensor product, and an operation with
no outputs is scalar-valued. The quotient norm is the supremum over
representatives. The dual norm is
$r^\vee(\phi)=\inf_{x\ne0}(\nu\phi(x)-r(x))$.

For $f:X\to Y$ define
\[
            r^\#(f)=\inf_{0\ne g:Y\to X}
                         \bigl(\nu\tr_X(gf)-r(g)\bigr).
\]
This is the dual norm transferred by the spherical trace pairing,
which is perfect since on each simple block it is the ordinary
matrix trace pairing multiplied by the nonzero simple dimension.
All differences of norms below are evaluated on nonzero maps.

\begin{lemma}\label{rn}
After passage to an algebraically closed, spherically complete valued
extension with value group $\RR$, there are additive norms $r$ on all
spaces of morphisms between words of $\M$ with the following properties.
Identities, associativity and unit constraints, braidings, twists,
pivotal maps and the inverses of these isomorphisms have nonnegative
value, as do the left and right cups and caps. Composition and tensor
product are superadditive, and on nonzero maps one has
\[
                       0\le r^\#-r\le 2\nu D .
\]
For direct sums one takes the minimum of the block norms.
\end{lemma}

We prove the lemma in three steps. First we use the modular
matrix to estimate every complete contraction of a list of tensors.
Next we turn the estimates for a finite list into lattices.
Finally we pass to a common valued field while controlling the
change of coordinates on each word.

\subsection{Complete contractions}
We adapt the construction of \cite[\S5]{K}. The simple dimensions $d_i$
of the center are algebraic integers.
No estimate for $\nu d_i$ in terms of $\nu D$ will be
needed. Work over $k=\overline{\QQ_p}$ with tensor words alone,
extending to direct sums at the end. Write $H_{XY}=\Hom_\M(X,Y)$,
keeping the word labels even when different words give isomorphic
objects.

A multilinear operation is viewed as a tensor, with a dual factor for
each input and a vector factor for each output. Use composition, tensor
product, bending strands in either direction, and the constant operations
given by the normalized maps listed in Lemma~\ref{rn}, each with
one output. Include also the tensors
\[
 P_{XY}(f,g)=\tr_X(gf)\quad(f\in H_{XY},\ g\in H_{YX}),
 \qquad D^2 P_{XY}^{-1}\in H_{XY}\tens H_{YX}
\]
with zero and two outputs respectively. A complete contraction matches all
outputs to inputs, respecting the ordered pairs of words, with repetitions
of the tensors allowed.

\begin{lemma}\label{contractions}
Every complete contraction of the listed tensors has nonnegative valuation.
\end{lemma}
\begin{proof}
\emph{From contractions to ribbon diagrams.}
First, a framed oriented link with simple labels has integral ribbon
value, with the empty link valued at $1$. Present its underlying link
as a closed braid by Alexander's theorem, propagating the colors along
its components. If $A_i$ is the matrix induced on the multiplicity of
$i$ in the braid word, the closure has value $\sum_i d_i\tr_{\rm lin} A_i$.
The matrices are defined over $\overline{\QQ}$, so the conclusion
of Proposition~\ref{braid} over $\CC$ gives integrality at our chosen
place. Adjusting the framings only multiplies by roots of unity
\cite[Proposition 6.7(ii)]{DGNO}.

Pair each output with a test morphism by $P$. At each vertex this gives
a closed ribbon diagram with slots for the arguments, since pairing
both outputs of $D^2P^{-1}$ in this way gives $D^2P$. For an edge labeled
by $H_{XY}$ the two slots may be bent to a column and a row on $Z=X^*Y$,
using the identifications
\[
 f\longmapsto(1_{X^*}\tens f)\coevr_X,\qquad
 g\longmapsto\ev_X(1_{X^*}\tens g).
\]
The row composed with the column is the spherical trace of $gf$.
Gluing two such slots uses the inverse of this pairing. Equivalently
we sum over a basis of columns $u_a:\one\to Z$ and the rows
$v_a:Z\to\one$ dual for composition. The sum $\Pi_Z=\sum_a u_a v_a$
is the projector onto the unit isotypic part of $Z$.

Consider a connected contraction graph, with one vertex for each
tensor and one edge for each matched pair. Join slots first along
a spanning tree. At each
join the two diagrams are still separate. With the remaining slots filled,
their complements are a row and a column, so inserting $\Pi_Z$ has the
same effect as connecting the strands by $1_Z$. At each subsequent join
within one diagram we use $\Pi_Z$ itself. Indeed the connecting bundle
of strands can be passed over the other strands with its end framings
matched. After expanding $\sum_a u_a v_a$, naturality moves the two
maps to the ends of this bundle, leaving only the unit between them.
This recovers exactly the sum prescribed at the slots.

Let $M_i(Z)$ denote a zero-framed meridian of color $i$ around $Z$.
On a simple $j$ it acts by $S_{ij}/d_j$, as is seen by closing the
$j$-strand. For the unnormalized modular matrix, $S_{\one i}=d_i$ and
$S^2=D^2(\delta_{i,j^*})_{ij}$. Taking its unit row gives
\[
                         \Pi_Z=D^{-2}\sum_i d_i M_i(Z)
\]
by naturality. After this expansion the diagrams contain only
structural maps. Erase the unit strands by our normalization and
expand each word into its simple strands.

\emph{Orienting the strands.}
For the chosen representatives the pivotal maps on simples are
$j'_X=\epsilon_X\id_X$, where $\epsilon_X=1$ for distinct dual
labels and $\epsilon_X=\pm1$ for self-dual labels. Indeed,
$j_{X^\vee}=(j_X^\vee)^{-1}$ gives the first assertion. For the second,
the map $u\mapsto u^\vee j_X$ on $\Hom(X,X^\vee)$ is an involution
by the same identity and naturality. This space is one-dimensional.
Thus, with the transported dualities,
\[
 \evr_X=\epsilon_X\ev_{X^*},\qquad
 \coevr_X=\epsilon_X^{-1}\coev_{X^*}.
\]
On a component with distinct dual labels, orient the strands so that
one label occurs on all upward segments and its dual on all downward
segments. This is consistent because a turn exchanges the two labels.
Orient self-dual components arbitrarily. At each turn we may now use
the cap or cup required by the orientation, at the cost of at most a
sign by the displayed formulas. Crossings and twists respect the
chosen dual labels by the ribbon axioms. Explicit pivotal maps contribute
only signs. The resulting diagrams therefore have the values of
framed oriented links up to sign.

\emph{The valuation bound.}
Let $l$ vertices have two outputs and $t$ have none. All other
vertices have one output, so the number of edges off the tree is
$b=1+l-t$. Each two-output vertex contributes $D^2$, and each of the
$b$ meridian expansions contributes $D^{-2}$ times an integral linear
combination of diagrams. Thus the valuation of
the contraction is at least
\[
                     2(l-b)\nu D=2(t-1)\nu D .
\]
This suffices for $t\ge1$.

For $t=0$ choose one edge off the tree
and cut it, leaving a connected tensor with one input and one output,
say $A\in\End_k(H_{XY})$. Closing $m$ copies in a cycle again gives a connected contraction
with no zero-output vertices. The same bound now gives
$\nu\tr_{\rm lin}(A^m)\ge-2\nu D$ for every $m\ge1$. If the distinct
nonzero eigenvalues are $\lambda_1,\ldots,\lambda_s$ with multiplicities
$n_a$, the traces at $m,\ldots,m+s-1$ are the product of a fixed
invertible Vandermonde matrix with $(n_a\lambda_a^m)_a$. Thus every
$\nu(n_a\lambda_a^m)$ is bounded below independently of $m$. This forces
$\nu\lambda_a\ge0$, so the original contraction $\tr_{\rm lin}(A)$ is
integral as well. Disconnected contractions are products.
\end{proof}

\subsection{Integral bases for finite collections}
The following variant of \cite[Lemma 5.3]{K} applies directly over
$k=\overline{\QQ_p}$. The valuation may be nondiscrete.
The main point is to pass from contractions to polynomial functions
constant on an orbit. Both polarization and averaging introduce
denominators, but the loss in valuation on an $m$th power is only
$O(\log(m+1))$.

\begin{lemma}\label{finite-lattices}
Let $K$ be a field of characteristic zero with a real-valued
non-Archimedean absolute value such that $|p|<1$ for a prime $p$,
and let $O$ be its valuation ring. Let $x$ be a finite tuple of mixed
tensors in finitely many finite-dimensional $K$-spaces $V_a$ and
their duals. Suppose that every complete contraction of copies of
these tensors belongs to $O$. Then there are a finite extension $F/K$,
a valuation ring $W$ of $F$ with $W\cap K=O$, and bases of the
$V_a\otimes_K F$ in which all entries of $x$ belong to $W$.
\end{lemma}
\begin{proof}
Omit zero spaces and tensors involving them. The empty tuple needs
no argument. Fix bases, put
$G=\prod_a\mathrm{GL}(V_a)$ and let $E$ be the direct sum of the
tensor products containing the entries of the tuple. Write
$O[E]\subset K[E]$ for the polynomials with integral coefficients.
Normalize the additive valuation by $\nu(p)=1$, so its restriction to
$\QQ$ is the usual $p$-adic valuation.

\smallskip\noindent
\textit{Invariant polynomials.}
First consider an invariant multilinear form on copies of $E$ with
coefficients in $O$. Restrict each argument to a single summand. The
scalar matrices force equal numbers of $V_a$ and $V_a^\vee$ for every
$a$ in any nonzero restriction. For one space of dimension $d$ with $n$
occurrences of each kind the invariant space is the commutant on its
$n$th tensor power. Schur--Weyl duality in characteristic zero spans
this space by operators $P_\sigma$ moving position $i$ to $\sigma(i)$.
The following integral minor suffices to control the coefficients.

Order the permutations lexicographically and retain those having no
decreasing subsequence of length $d+1$. They still span. Indeed, for
the positions $I$ of such a subsequence,
$\sum_{\tau\in\mathfrak S_I}\operatorname{sgn}(\tau)P_{\sigma\tau}=0$
by $\bigwedge^{d+1}V_a=0$, and every term except $P_\sigma$ is earlier
in the order. For each retained $\sigma$ let $c_i$ be the longest length
of a decreasing subsequence ending at position $i$. Then
$1\le c_i\le d$ and $\sigma$ is increasing within each class of equal
$c_i$. Inspect the matrix entry from the word $c$ to the word $b$ with
$b_{\sigma(i)}=c_i$. This entry is $1$ on precisely the permutations
carrying each class to its prescribed set of positions, and $\sigma$
is the earliest of these. The resulting minor is unitriangular. Taking
the tensor product of the minors for the different $a$ proves that
integral multilinear invariants are $O$-linear combinations of contractions.

Let $h\in O[E]$ be invariant and homogeneous of degree $e>0$.
Polarize $h^m$ over $K$ to the unique symmetric multilinear form
with that diagonal. It is invariant. Each coefficient is a coefficient
of $h^m$ divided by the number of ordered terms giving the corresponding
monomial, a multinomial $\binom{me}{b_1,\ldots,b_q}$ with $q=\dim E$.
By the factorial valuation formula, each $p^j\le me$, $j\ge1$,
contributes
\[
 \lfloor me/p^j\rfloor-\sum_i\lfloor b_i/p^j\rfloor\le q-1
\]
to the valuation of this multinomial. Multiplication by
$p^{(q-1)\lfloor\log_p(me)\rfloor}$ thus clears all denominators.
Evaluating the resulting form on copies of $x$ gives
$m\nu h(x)\ge -(q-1)\lfloor\log_p(me)\rfloor$.
Letting $m$ tend to infinity gives $h(x)\in O$. The same holds
for every invariant in $O[E]$ by taking homogeneous components.

\smallskip\noindent
\textit{Polynomials constant on the orbit.}
Suppose that $f\in O[E]$ satisfies $f(gx)=c$ in $K[G]$ for some
$c\in K$. We claim that $c\in O$. We average $f(gY)^m$ in $g$,
where $Y$ varies in $E$, and bound the denominators of the average.

For one factor $\mathrm{GL}_d$ write $X=(X_{ij})$,
$\Delta=\det X$ and $\partial_\Delta=\det(\partial/\partial X_{ij})$.
On $\Delta^{-n} K[X]$ for fixed $n\ge0$ define
\[
 R_n\left(\frac{P}{\Delta^n}\right)
   =\frac{(\partial_\Delta^n P)(0)}{N_{d,n}},
 \qquad N_{d,n}=\prod_{i=0}^{d-1}\frac{(n+i)!}{i!}.
\]
This functional is invariant under right translation. Indeed, the
chain rule gives
$\partial_\Delta(P(Xu))=\det(u)(\partial_\Delta P)(Xu)$
for $u\in\mathrm{GL}_d(K)$, so the $n$ factors of $\det(u)$
cancel the change in the denominator. Also $R_n(1)=1$ by Cayley's
identity
\[
 \partial_\Delta\Delta^\ell
    =\ell(\ell+1)\cdots(\ell+d-1)\Delta^{\ell-1}
    \qquad(\ell\ge1).
\]
To see this, covariance reduces the calculation to $X=I$. In the term
indexed by $\sigma\in\mathfrak S_d$ in $\partial_\Delta$, distribute
the derivatives among the $\ell$ determinant factors. A contribution
at $I$ requires each factor to receive a union of cycles of $\sigma$.
Each such assignment contributes $1$ after multiplication by
$\operatorname{sgn}(\sigma)$. Summing gives
$\sum_\sigma\ell^{\#\mathrm{cycles}(\sigma)}$, which is the displayed
product by inserting the last letter as a singleton or after an
existing letter.

For a monomial $P=X^\alpha$, the numerator in $R_n$ is
$([X^\alpha]\Delta^n)\prod_{ij}\alpha_{ij}!$. A nonzero coefficient
requires every row sum of $\alpha$ to be $n$, whence
\[
 \frac{N_{d,n}}{\prod_{ij}\alpha_{ij}!}
  =\prod_{i=0}^{d-1}\binom{n+i}{i}
      \prod_{i=1}^d\binom{n}{\alpha_{i1},\ldots,\alpha_{id}}.
\]
Its valuation is $O_d(\log(n+2))$ by the factorial estimate above.

Since inverse matrices are adjugates divided by determinants,
$f(gY)^m$ has a numerator over $O$ with a common denominator
$\prod_a\Delta_a^{m n_a}$ for fixed integers $n_a\ge0$.
Apply the product of the functionals $R_{m n_a}$ coefficientwise
in $Y$. Replacing $Y$ by $uY$ right translates $g$ by $u$.
Thus the result is a $G$-invariant polynomial, since $G(K)$ is
Zariski dense. Its value at $x$ is $c^m$. The estimate shows that
multiplication by $p^{e_m}$ for some integer
$e_m=O(\log(m+1))$ makes every coefficient integral. Thus
$m\nu c\ge-e_m$ by the invariant case. This proves the claim.

\smallskip\noindent
\textit{Valuation and descent.}
Let $\eta\in G(K(G))$ be the generic point and let $R\subset K(G)$
be the $O$-algebra generated by the coordinates of $\eta x$.
If $f\in O[E]$ and $f(\eta x)=c\in K$, the injection
$K[G]\hookrightarrow K(G)$ gives $f(gx)=c$ in $K[G]$.
The preceding claim therefore gives $R\cap K=O$. In particular $p$
is a nonunit of $R$. Choose a maximal ideal $\mathfrak m$ containing $p$ and a
valuation ring $U$ of an algebraic closure $L$ of $K(G)$ dominating
$R_{\mathfrak m}$
(\href{https://stacks.math.columbia.edu/tag/00IA}{Stacks Project, Tag 00IA}).
Thus $p$ remains a nonunit in $U$, which forces $U\cap K=O$. Indeed, for
$a\in K$ with $|a|>1$ we have $p^{-1}a^{-s}\in O$ for large $s$.
If $a$ belonged to $U$, then $p^{-1}$ would belong to $U$ as well.

Let $K'$ be the algebraic closure of $K$ inside $L$ with the induced
valuation. Both $K'$ and $L$ are algebraically closed and nontrivially
valued. The valuation on $L$ need not have rank one. By Robinson's model completeness theorem
\cite[Corollary 4.4.3]{PD}, a finite system of polynomial equations
and conditions of membership in the valuation ring with coefficients
in $K'$ has a solution in $K'$ whenever it has one in $L$.
Take matrix variables $g_a,h_a$ with
$g_ah_a=h_ag_a=I$ and require the coordinates of $gx$ to be integral.
These coordinates are polynomials in the entries of the $g_a,h_a$,
using $h_a^{\mathsf t}$ on dual factors. The generic matrices $\eta$
and their inverses give a solution in $L$ since $R\subset U$.
A solution in $K'$ generates a finite extension $F/K$.
Taking $W=U\cap F$ and applying the $g_a^{-1}$ to the initial bases
proves the lemma.
\end{proof}

\subsection{Simultaneous norms}
\begin{proof}[Proof of Lemma~\ref{rn}]
Exhaust the countable tensor list by increasing finite systems.
Since $k$ is algebraically closed, Lemmas~\ref{contractions}
and~\ref{finite-lattices} give bases over $k$ at every stage $n$
making the corresponding tensors integral. Choose arbitrary bases on
spaces still absent and let $r_n$ be the minimum coordinate valuation.
For a pair of spaces where $P$ and its scaled inverse have been included,
their matrices give
\[
                 r_n(f)\le r_n^\#(f)\le r_n(f)+2\nu D .
\]
In fact $r_n^\#(f)$ is the minimum valuation of the coordinates of
$P(f,-)$ in the dual basis. The second inequality follows upon applying
$D^2P^{-1}$ to this functional. Each nonzero identity has value zero
eventually, by integrality and idempotence.

\smallskip\noindent
\textit{The valued extension.}
We use the field construction of \cite[Lemma 5.4]{K}. For a nonprincipal
ultrafilter $\mathcal U$ on the positive integers put
\[
 \lambda((x_n))=\lim_{\mathcal U}\nu x_n\in[-\infty,+\infty],
 \qquad
 L=\{x\in k^{\mathbb N}:\lambda(x)>-\infty\}/\{x:\lambda(x)=+\infty\}.
\]
The ultrametric inequality makes the denominator an ideal, and a class
of finite value has an inverse by termwise inversion wherever nonzero.
The valuation induced by $\lambda$ extends that of $k$ on constants
and has group $\RR$ by density of rational values. Lift a monic polynomial
coefficientwise. On a set in $\mathcal U$ the coefficient valuations are
bounded below, so the same holds for its roots by dominance of the leading
term at sufficiently negative valuations. Factoring termwise over $k$
therefore splits the polynomial over $L$.

A nested family of closed balls has a countable cofinal subfamily by
the real ordering of the valuation bounds. For a decreasing sequence
with centers $x_i=[(x_{i,n})_n]$ and bounds $t_i$, choose the largest
$m=m(n)\le n$ such that
\[
              \nu(x_{i,n}-x_{j,n})\ge t_i-1/m
                     \qquad(1\le i\le j\le m).
\]
By nesting, each fixed $m$ satisfies these tests on a set in $\mathcal U$, so
$m(n)\to_{\mathcal U}\infty$. The sequence $x_{m(n),n}$ represents a
point of all the balls, being bounded already by the first test. This
proves spherical completeness.

In a finite-dimensional normed space over $L$, a subspace $U$ with an
orthonormal basis is spherically complete coordinatewise.
For $x\notin U$ the nonempty sets $\{u\in U:r(x-u)\ge t\}$ are nested
closed balls. A point $u_0$ in their intersection maximizes $r(x-u)$.
Consequently $y=x-u_0$ satisfies
$r(y+u)=\min\{r(y),r(u)\}$ for all $u\in U$. Indeed this follows
from maximality for $r(u)=r(y)$ and from the ultrametric inequality
otherwise. The full value group lets us rescale $y$ to value zero,
extending the orthonormal basis. Induction gives bases adapted
to any flag. In particular quotient norms are attained and extending
a functional by zero on the extra basis vectors preserves its dual norm.

\smallskip\noindent
\textit{Controlling the change of bases.}
An arbitrary sequence of lattice bases need not converge in fixed
coordinates. Instead use the stage-$n$ lattice bases of
$T_{ab}^c=\Hom_\M(c,ab)$ for simple labels $a,b,c$ as coordinates for
the category. When $a$ or $b$ is the unit, the nonzero spaces here
have the canonical basis given by the identity. We keep these bases
fixed, as they are eventually orthonormal. For a basis column $u$,
the row $p_u$ defined by $p_u u'=\delta_{u,u'}\id_c$ satisfies
\[
                   r_n^\#(p_u)=\nu d_c,\qquad
                   r_n(p_u)\ge\nu d_c-2\nu D
\]
eventually. Decompose every fixed word along a binary tree using these
columns and rows. The resulting matrix units for maps between two words
are finite composites and tensor products of the columns and rows.
Their trace duals are the opposite matrix units divided by the corresponding
$d_c$. Hence both bases have values bounded below independently of $n$
once the finitely many necessary operations are included. The bound may
depend on the words. Write $e_i$ for the tree matrix units,
$e_i^\vee$ for their trace duals and $w_j$ for the lattice basis.
For the change $C_n$ from tree to lattice coordinates,
\[
 \min_j\nu((C_n)_{ji})=r_n(e_i),\qquad
 \nu((C_n^{-1})_{ij})=\nu\tr(e_i^\vee w_j)\ge r_n(e_i^\vee),
\]
since $r_n(w_j)=0$. Thus both matrices have bounded denominators
for the fixed words and remain inverse over $L$.

Consider the finite tuple consisting of the associativity and
braiding matrices on simples, their inverses, and the left and right
cups and caps on simples. In particular the associativity matrices
compare two tree bases on a triple product. The bounds just proved
give bounded denominators for this tuple in the varying coordinates.
The unit constraints are fixed, as are the twists and pivotal scalars
on simple labels. The limit of the tuple over $L$ satisfies all the
same polynomial identities. We verify that it represents the original
ribbon category.

\smallskip\noindent
\textit{Closedness of the orbit.}
Consider this finite tuple as a point over $k$ with the action by change
of bases of $G_0=\prod_{a,b,c}\mathrm{GL}(T_{ab}^c)$,
where both inputs are nonunit and zero spaces are omitted. At every
point of the orbit closure the pentagon, unit, hexagon, inverse,
duality and ribbon equations still hold. Indeed the tensor product on the additive category of tuples
of vector spaces is given by the fixed multiplicity spaces $T_{ab}^c$.
Composition, tensoring and direct sums in these coordinates express the
equations polynomially, with inverse matrices included as variables.
Each point therefore gives a rigid braided fusion category with the same
simple labels and dual labels.

At any such point a stabilizer element is a tensor structure on the
identity additive functor with identity unit comparison, preserving the
braiding and displayed dualities. Its tensorators on pairs of simples
are exactly the changes of multiplicity bases, up to the inverse convention.
There are finitely many tensor isomorphism classes by
\cite[Theorem 2.31]{ENO}. Within a class all changes are induced by
natural automorphisms on the simples, hence by scalars $z_a$ acting on
$T_{ab}^c$ by $z_a z_b/z_c$. The unit and the nonzero duality maps impose
exactly $z_{\one}=1$ and $z_a z_{a^*}=1$. Indeed a change by these scalars multiplies the unit channel of
$a a^*$ by $z_a z_{a^*}$, and both the cap and the cup in that channel
are nonzero. Conversely the stated equations preserve every chosen
duality map, and the scalar changes preserve the braiding since
$z_a z_b=z_b z_a$. In the kernel one has $z_a^m=z_c$
for every constituent $c$ of $a^m$, by induction. Among the first
$1+|\Irr\M|$ powers two have a common constituent, bounding the order
of each $z_a$. Thus the kernel is finite. Every stabilizer has
dimension equal to the number of unordered pairs of distinct dual
labels. The orbit dimension formula therefore gives the same dimension for
every orbit in the closure. Since the original orbit is open in its
irreducible closure, any orbit on the boundary would have strictly
smaller dimension. This proves closedness.

The defining polynomials of this closed orbit have coefficients in
$k$. They vanish at every stage, hence also on the limiting tuple
over $L$, since its entries are represented by sequences of bounded
denominator. The orbit map onto the closed orbit is surjective and
remains so under scalar extension. Its fiber over the limiting tuple
therefore has a point over the algebraically closed field $L$. This gives a single
change of bases for the simple data, inducing a ribbon equivalence
that respects the fixed unit and the chosen dualities.

Finally every fixed operation in tree coordinates is computed by finitely
many operations on the simple data, using the fixed $d_i^{-1}$ for trace
duals. Its matrix in lattice coordinates is
\[
               A_{\rm lat}=
    \Big(\bigotimes_{\rm out} C_n\Big) A_{\rm tree}
    \Big(\bigotimes_{\rm in} C_n^{-1}\Big),
\]
with the appropriate matrix on each space. This formula passes to $L$,
and the left side is eventually integral. Thus the limiting matrices
$C_{XY}$ from the tree coordinates to the lattice coordinates define
norms by
\[
             r(f)=\min_i \nu\bigl((C_{XY}[f]_{\rm tree})_i\bigr).
\]
They give the required inequalities simultaneously. Transport these
norms along the ribbon equivalence above, using its tensor constraints on
each word. For finite direct sums the minimum convention preserves
the inequalities by matrix multiplication and the decomposition of
the trace pairing into opposite blocks.
\end{proof}

\section{Norms under a central functor}\label{sec:descent}

Until the proof of Theorem~\ref{main} is complete, $\D$ and $\E$
are split spherical fusion categories over the algebraically closed,
spherically complete valued field of Lemma~\ref{rn}. We retain the
normalized duality at the tensor unit. In either category the simple
dimensions $d_i$ are nonzero. They satisfy $\nu d_i\ge0$ since they
are eigenvalues of integral fusion matrices.

Let $F:\D\to\E$ be a dominant spherical tensor functor. Suppose that
$\D$ is braided and $F$ has a braided lift to $\cZ(\E)$. For each
$U\in\D$ this gives a half-braiding
\[
         c_{U,Z}:F(U)Z\xrightarrow{\sim}ZF(U),\qquad Z\in\E,
\]
natural in arbitrary maps of $Z$, with $c_{U,F(V)}=F(c_{U,V})$ under
the tensor constraints.

Words in $\D$ are finite direct sums of tensor products of simple
representatives, with the empty product allowed. A word in $\E$ is
an image $F(U)$ with the specified presentation of $U$. We use the tensor and
duality comparisons of $F$ to identify products and duals of these
words, and take the full morphism spaces in $\E$ between them.
All norms below refer to the specified presentations. In particular,
we do not identify two norms merely because the underlying objects
of $\E$ are isomorphic.
Dominance and semisimplicity imply that every object of $\E$ is a
retract of a word. Finite sums are essential here. For instance,
in a pointed source category every tensor product of simples is
invertible and hence has simple image.

\begin{proposition}\label{sn}
Assume that the word spaces of $\D$ carry norms $r$ as in
Lemma~\ref{rn}, allowing an arbitrary uniform constant in place of
$2\nu D$. Then the word spaces of $\E$ carry additive norms $s$
such that, for a fixed $c$,
\begin{equation}\label{eq:s}
\begin{gathered}
 s(Fa)\ge r(a),\qquad s(gf)\ge s(g)+s(f),\qquad
 s(f\tens h)=s(f)+s(h),\\
 s(\id_U)=0\quad(U\ne0),\qquad 0\le s^\#-s\le c.
\end{gathered}
\end{equation}
Direct sums have the minimum norm. Bending strands and composing with
images of braids or structural isomorphisms of $\D$ preserve the norm.
\end{proposition}

\begin{proof}
We adapt \cite[Lemma 6.1]{K}. First we construct coordinate norms $b$
for which tensor products are additive up to a uniform error. We use
the central structure to bound the change in $b$ under a permutation
of an arbitrary number of factors. Repeated squaring then removes both
errors. Exact additivity on tensor products of maps will permit us
to cancel an auxiliary factor in Lemma~\ref{partial}.

\emph{Block coordinates.}
For every word $U$ of $\D$ and every simple $i$ choose an orthonormal
basis of columns $u:i\to U$. Let $p_u$ be the composition-dual rows,
so that $\sum_u u p_u=\id_U$, summing over all labels. The trace of
$p_u u'$ gives
\[
         r^\#(p_u)=\nu d_i,\qquad r(p_u)\ge\nu d_i-c_0
\]
where $c_0$ is the given upper bound on $r^\#-r$. In particular
the rows have a uniform lower bound. For $f:F(U)\to F(V)$ use the
coordinates
\[
         f_{vu}=F(p_v)fF(u)\in\Hom_\E(Fi,Fj),
         \qquad u:i\to U,\quad v:j\to V .
\]
Fix bases of these finitely many block spaces and let $b(f)$ be the
minimum valuation of all the resulting entries.
We have, with a constant $C$ independent of all words,
\begin{equation}\label{eq:comparison}
\begin{array}{ll}
 b(gf)\ge b(g)+b(f)-C,& b(Fa)\ge r(a)-C,\\
 b(f\tens h)\ge b(f)+b(h)-C,& |b^\#(f)-b(f)|\le C .
\end{array}
\end{equation}
For composition use the finitely many composition tables for the
blocks. For the second estimate extract the scalar $p_v a u$ when the
labels agree, using $r(\id_i)=0$. The latter follows from integrality
and idempotence of the identity. For the fourth estimate the trace pairing is a direct
sum of the fixed perfect pairings on opposite blocks, and a single
opposite block suffices to test a minimizing coordinate.

For the tensor estimate, fix decompositions of each $ij$ into simples,
with columns $z:k\to ij$ and rows $p_z$. A product $UU'$ has a second
decomposition with columns and rows
\[
              (u\tens u')z,\qquad p_z(p_u\tens p_{u'}),
              \qquad u:i\to U,\quad u':j\to U'.
\]
These have $r$-values bounded below uniformly, since the $z,p_z$
form a fixed finite list and composition and tensor product are
integral for $r$. The transition matrices in both directions have
the same kind of bound. Indeed their entries are obtained by
composing a row of one decomposition with a column of the other,
and $r(\id_k)=0$. In the product decompositions of source and target
the blocks of $f\tens h$ are obtained from $f_{vu},h_{v'u'}$ by the
finitely many bilinear maps
\[
                  (\xi,\eta)\longmapsto F(p_w)(\xi\tens\eta)F(z),
\]
where $w$ is a column for the target pair of simple labels. Changing
back to the chosen coordinates on the two words incurs a uniformly
bounded loss. The number of summands never enters these estimates,
by the ultrametric inequality.

We also need an upper bound for the tensor product. For nonzero $f,h$,
choose opposite maps pairing nontrivially with each. By multiplicativity
of the trace their tensor product pairs nontrivially with $f\tens h$,
so $f\tens h\ne0$. Testing $b^\#(f\tens h)$ on such pure
tensors and applying \eqref{eq:comparison} gives
\[
 b(f\tens h)\le b^\#(f\tens h)+C
             \le b^\#(f)+b^\#(h)+2C
             \le b(f)+b(h)+4C .
\]

\emph{Reordering factors.}
We next bound the cost of regrouping factors independently of their
number. For $f:F(X)\to F(Y)$ put
$\widehat f=(1\tens f)\coevr_{F(X)}$. For $g:F(Z)\to F(T)$ the
rigidity identities and naturality in the second variable give
\[
 \widehat{f\tens g}
   =(1_{F(Z)^*}\tens c_{T,F(X^*Y)})(\widehat g\tens\widehat f)
   =(1_{F(Z)^*}\tens\widehat f\tens1_{F(T)})\widehat g.
\]
The first expression on the right moves $F(T)$ past the second
column. The second expression inserts the bent $f$ inside the
right cup for $F(Z)$, as required by the duality of a product.
Likewise $c_{U,F(V)}(u\tens v)=v\tens u$ for arbitrary columns
$u:\one\to F(U)$ and $v:\one\to F(V)$. Indeed apply naturality
to $v$ and then precompose with $u$. Thus a lifted braid takes the
bent product of any list to the product of the individual columns.
Another lifted braid permutes those columns, and we can then undo
the first construction in the new order. The composite is the image
under $F$ of a single braid whose $r$-value, like that of its inverse,
is nonnegative independently of length.

To compare the unbent products we therefore bend the whole word
once, apply the composite, and undo the bend. These three steps
use a fixed number of operations in \eqref{eq:comparison}, with
integral cups, caps, identities and braids in $\D$. Applying the
same argument to the inverse permutation gives a two-sided bound
independent of the number of factors. This argument uses no
naturality in the first variable for maps of $\E$.

\emph{Repeated squaring.}
Choose $H\ge C$ bounding both the change under reordering and the
absolute difference $|b(f\tens h)-b(f)-b(h)|$ on nonzero maps.
Set $s(0)=+\infty$. For $f\ne0$ put $a_n=b(f^{\tens 2^n})$.
Since $|a_{n+1}-2a_n|\le H$, the intervals
\[
                 \left[\frac{a_n-H}{2^n},\frac{a_n+H}{2^n}\right]
                 \qquad(n\ge0)
\]
are nested with lengths tending to zero. Their common point $s(f)$
satisfies
\begin{equation}\label{eq:sb}
            |b(f^{\tens 2^n})-2^n s(f)|\le H
            \qquad(n\ge0).
\end{equation}
In particular $s$ differs from $b$ by at most $H$. Applying the first
two inequalities of \eqref{eq:comparison} to the $2^n$-th tensor
powers, dividing by $2^n$ and passing to the limit gives
$s(gf)\ge s(g)+s(f)$ and $s(Fa)\ge r(a)$, since
$r(a^{\tens 2^n})\ge 2^n r(a)$. Scalar homogeneity is immediate.

For $f,h\ne0$, regrouping $(f\tens h)^{\tens 2^n}$ into two powers gives
\[
 \left|b((f\tens h)^{\tens 2^n})
     -b(f^{\tens 2^n})-b(h^{\tens 2^n})\right|\le 2H .
\]
Thus $s(f\tens h)=s(f)+s(h)$. Each term of the expansion of
$(f+g)^{\tens 2^n}$ now has $s$-value at least
$2^n\min\{s(f),s(g)\}$, hence $b$-value at least
$2^n\min\{s(f),s(g)\}-H$. Taking the minimum for $b$ and passing to
the limit proves the ultrametric inequality for $s$.

For opposite maps, \eqref{eq:comparison} gives
$b(f)+b(g)\le\nu\tr(gf)+C$. Taking dyadic powers as above yields
$s(f)+s(g)\le\nu\tr(gf)$, so $s^\#\ge s$. Dualizing the comparison
at $n=0$ in \eqref{eq:sb} gives $s^\#\le b^\#+H\le s+C+2H$.
The identity of a nonzero word has value zero by the bound on
images under $F$ and idempotence. The integral inclusions and
projections of direct sums give the minimum rule in both directions.
The remaining isometries follow by applying the inequalities to the
indicated operations and their inverses.
\end{proof}

\section{Lifting a scalar without a fiber functor}\label{lifting}
In the setting of Proposition~\ref{sn}, let $q:P\twoheadrightarrow B$ be a
quotient of a word in $\E$, with $B\ne0$. In this section $B$ denotes
an arbitrary object. Put
\[
 K=\ker q,\qquad S=\im q^*\subset P^*,\qquad X=PP^*,\qquad
 \iota=(1_B\tens q^*)\coev_B:\one\longrightarrow BP^*.
\]
Define $T\subset PS\subset X$ and $\ell:T\to\one$ by pulling back
$\iota$ along the restriction of $q\tens1_{P^*}$ to $PS$. In particular
\[
             (q\tens1_{P^*})|_T=\iota\ell .
\]
Under rigidity $\iota$ corresponds to $q\ne0$, so it is monic. For any section $u$ of $q$, the map $(u\tens q^*)\coev_B$
factors through $T$ and gives a section of $\ell$.

For the partial trace argument we need a nonzero scalar-valued map
that lifts through $\ell$ with arbitrarily small loss of norm.
We may vary its source, and we measure the lift in the ambient
word $X$. Thus no norm on a space of maps to $B$ is needed.

\begin{lemma}\label{lift}
For every $\varepsilon>0$ there are a word $Y$ and a map $t:Y\to X$
factoring through $\bar t:Y\to T$ such that $\ell\bar t\ne0$ and
\[
                  s(\ell\bar t)<s(t)+\varepsilon .
\]
\end{lemma}
\begin{proof}
We adapt \cite[Lemma 6.2]{K}. We perform the restrictions and
quotients on multiplicity spaces and weight the resulting determinant
valuations by Frobenius--Perron dimensions. The point of the weights
is to recover an additive and multiplicative measure of size
$w(U)=\FP(U)$, even when the category has no fiber functor.

\smallskip\noindent
\textit{Norms on multiplicity spaces.}
For each simple $i$ in $\E$, choose a word epimorphism $u_i:G_i\to i$
and a section $v_i$. Put
\[
 H_i(W)=\Hom_\E(i,W),\qquad \alpha_{W,i}(x)=s(xu_i)
\]
for each word $W$. The map $x\mapsto xu_i$ is injective. Write
$\alpha_W$ for this family of norms. For any map $f:U\to V$ between
words, $\alpha_{V,i}(fx)\ge\alpha_{U,i}(x)+s(f)$.

We need two bounds uniform in the words. First, in the decomposition
\begin{equation}\label{prod}
 H_k(UV)=\bigoplus_{i,j} H_i(U)\tens H_j(V)\tens\Hom(k,ij)
\end{equation}
given by $(x,y,z)\mapsto(x\tens y)z$, the norm $\alpha_{UV,k}$
differs by at most a constant $C$ from the minimum of the projective
tensor norms, using fixed bases in the last factor. Indeed, for a
basis map $z:k\to ij$ we have
\[
       (x\tens y)z u_k=(x u_i\tens y u_j)(v_i\tens v_j)z u_k .
\]
The maps $(v_i\tens v_j)z u_k$ form a fixed finite list of word
maps. Thus \eqref{eq:s} gives the lower bound on pure tensors, hence
on sums by the definition of the projective norm.

For the other inequality choose
orthonormal bases of $H_i(U)$ and $H_j(V)$. A coordinate functional
$\phi$ on $H_i(U)$ extends from $\{x u_i\}\subset\Hom(G_i,U)$ with
the same dual norm, of value zero. Represent the extension by
$g:U\to G_i$ via the trace pairing. Then $s^\#(g)=0$, so $s(g)\ge-c$
by \eqref{eq:s}. By cyclicity and simplicity,
\[
 \phi(x)=\tr_{G_i}(gxu_i)=\tr_i(u_i g x),\qquad
 u_i g x = \phi(x)d_i^{-1}\id_i.
\]
Likewise take $h:V\to G_j$ for a coordinate $\psi$. For $a:k\to UV$
the coordinate corresponding to $\phi,\psi,z$ is the scalar
endomorphism of $k$
\[
          d_i d_j\, z^\vee(u_i\tens u_j)(g\tens h)a u_k v_k ,
\]
where $z^\vee:ij\to k$ is the composition-dual row. The word map
$(g\tens h)a u_k$ has value at least $\alpha_{UV,k}(a)-2c$. To
obtain the coordinate, we apply one of finitely many fixed linear
functionals on the spaces $\Hom(G_k,G_iG_j)$. This proves the other
inequality after enlarging $C$. A useful feature of the product norm
in \eqref{prod} is that filtrations on opposite sides can be taken
in either order with identical norms on the common subquotients.
Indeed, choose bases adapted to the two filtrations separately and
take their products.

Second, every subobject $U\subset W$ of a word is the image of an
idempotent $e$ with $s(e)\ge-c$.
For each $i$ choose an orthonormal basis $x_a$ of $H_i(U)$ with the
restricted norm. Extend its coordinate functionals as above to obtain
$g_a:W\to G_i$. Then $e=\sum_{i,a}d_i x_a u_i g_a$ has image in $U$
and restricts to the identity on $U$ by the same calculation and
Schur's lemma. The bound uses only $\nu d_i\ge0$, even if $d_i$
is a nonunit.

\smallskip\noindent
\textit{Determinant comparison.}
For a norm $\gamma$ on a vector space assign value zero to the wedge of
an orthonormal basis, and denote the value of a fixed determinant vector
by $v(\gamma)$. For a family of norms $\gamma_i$ on an object $U$ put
\[
                 v(\gamma)=\sum_i w(i)v(\gamma_i).
\]
We use compatible vectors along exact sequences. All differences
between two norms on the same determinant line are independent of
this choice. Determinant values add for restriction followed by
quotient, by adapted bases. They are monotone, as follows by
successive passage to one-dimensional subquotients. Thus if
$\gamma\le\eta\le\gamma+a$ pointwise, then
\[
 0\le v(\eta)-v(\gamma)\le a\sum_i w(i)\dim H_i(U)=a w(U).
\]
For an ordered pair the difference is a sum of nonnegative
differences on any filtration. In particular it can only decrease
on restriction or passage to a quotient.

Write $v(A)$ for the determinant value of the restricted norm on a
subobject $A$ of a normed object $W$. For $A,B'\subset W$ put
\[
       \Theta=v(A+B')+v(A\cap B')-v(A)-v(B')\ge0 .
\]
This is the difference of determinant values on $A+B'$ between the
restricted norm and the quotient norm from addition $A\oplus B'\to A+B'$,
since the kernel is the signed diagonal of $A\cap B'$ and addition is
integral for the minimum norm. Filter $W$ first by $A$, then by
the intersection with $B'$ in $A$ and the image of $B'$ in $W/A$.
Reversing the roles of $A$ and $B'$ changes the determinant values
on the four common subquotients as follows.
\[
\begin{array}{c|cccc}
 &A\cap B'& A/(A\cap B')&B'/(A\cap B')&W/(A+B')\\ \hline
 \text{change}&0&+\Theta&-\Theta&0 .
\end{array}
\]
Indeed, $A/(A\cap B')$ first has value $v(A)-v(A\cap B')$.
In the other order it appears as $(A+B')/B'\subset W/B'$,
of value $v(A+B')-v(B')$, since every representative of such a class
lies in $A+B'$. Interchange $A$ and $B'$ for the third column.
The outer columns follow from transitivity of restrictions and quotients.

\smallskip\noindent
\textit{A bounded comparison with many filtrations.}
Suppose the conclusion fails for $\delta>0$, so
$s(\ell\bar t)\ge s(t)+\delta$ for every such map. On the subobject
$UT^nV$ of $UX^nV$, for words $U,V$, contracting the middle by
$\ell^{\tens n}$ raises the restricted $\alpha$-values by at least $n\delta$.
Indeed, for $x:i\to UT^nV$, regard $xu_i$ as a map to $UX^nV$.
Bend it to a map $U^*G_i(X^{n-1}V)^*\to X$, retaining the first
$X$ as output. This is a map between words factoring through $T$
by naturality of rigidity. Apply the assumption, unbend isometrically
and repeat. This argument only uses dualities on the ambient words.

Fix $n$ with $n\delta>c$. We compare two bounds for the determinant
loss in lifting through $\ell^{\tens n}$. The contraction estimate
forces a loss of at least $n\delta-c$ per unit of Frobenius--Perron
dimension, since one projection onto $T^n$ costs at most $c$.
For the upper bound we place $m$ pairs $P,P^*$ across a single cut.
The comparison error across that cut is bounded uniformly in $m$, so one
pair has arbitrarily small defect as $m$ grows. An auxiliary direct
sum lets us use the same pair for all $n$ lifts.

Put $\Xi=\bigoplus_{j=0}^{n-1}X^j$. Filter by partial sums
with the step $X^j$ refined by $T^j\subset X^j$. For $m\ge1$ consider
the word with displayed cut
\[
 W_0=P_1\cdots P_m\ \big|\ (P_m^*\Xi_m)\cdots(P_1^*\Xi_1),
\]
where subscripts indicate copies. Compare its norm $\alpha$ with the
product norm $\alpha'$ of \eqref{prod} across this one cut.
Each filtration below is in one tensor factor on one side
of the cut. Thus on successive subquotients the induced product
norm is still given by \eqref{prod} with the two induced families
of norms, by adapted bases.
For each nonzero successive subquotient $W$, keep track of the order
of restrictions and quotients and put
\[
                 b(W)=\frac{v(\alpha|_W)-v(\alpha'|_W)}{w(W)},
\]
where the bars denote the induced norms. The bound $|b(W)|\le C$
persists because a pointwise comparison up to $C$ passes to both
restrictions and quotients. By additivity, if a filtration of $W$
has nonzero pieces $W'$, then
$w(W)b(W)=\sum_{W'}w(W')b(W')$.

At step $i$, apply the filtration of $\Xi_i$ to $W_{i-1}$.
On each piece filter by $K_i\subset P_i$ and $S_i\subset P_i^*$
in both possible orders. Denote the piece containing $T^j$ in the
$\Xi_i$ position by $E_{i,j}$, before these two filtrations.
Let $\Theta_{i,j}$ be the defect $\Theta$ for its two subobjects
with respect to the induced $\alpha$-norm, and put
$\theta_{i,j}=\Theta_{i,j}/w(E_{i,j})$. Multiplicativity gives
$w(E_{i,j})/w(W_{i-1})=w(T)^j/w(\Xi)$.

For each nonzero common subquotient keep the larger of the two $b$-values.
The $\alpha'$-norm is the same in the two orders. Thus on $E_{i,j}$
the table above gives the weighted sum of these maxima as
$w(E_{i,j})b(E_{i,j})+\Theta_{i,j}$. The remaining pieces
of the $\Xi_i$ filtration contribute a nonnegative increase. The
maxima need not come from a single filtration. To continue it
suffices to choose one nonzero subquotient $W_i$ and an order
realizing the largest $b$-value. This value is at least the weighted
mean just computed, so
\[
 b(W_i)-b(W_{i-1})\ \ge\
        \sum_{j=0}^{n-1}\frac{w(T)^j}{w(\Xi)}\theta_{i,j}.
\]
Since $b(W_m)-b(W_0)\le 2C$, there is a step $i$ at which, with
the same preceding choices for all $j$,
\begin{equation}\label{small}
             \sum_{j=0}^{n-1} w(T)^j\theta_{i,j}
                        \le \frac{2Cw(\Xi)}{m}.
\end{equation}

\smallskip\noindent
\textit{Recovering the lifts.}
At the selected step $i$ the unfiltered middle word
\[
 Z=P_{i+1}\cdots P_m(P_m^*\Xi_m)\cdots(P_{i+1}^*\Xi_{i+1})
\]
lies between $P_i$ and $P_i^*$. Move $Z$ to the far right by its
half-braiding. On the original word this is a lifted braid, hence an
isometry for $\alpha$. Naturality in the second argument makes it an
isometry on all the induced subquotients through step $i$. We no
longer need $\alpha'$. Denote the two outer subquotients selected
before step $i$ by $L,R$. Thus $W_{i-1}$ now has the form
$L(PP^*\Xi)RZ$. For each middle word repeat the same preceding
choices of restrictions and quotients on the outer factors, starting from
the norm of that whole word. Only then do we restrict along
subobjects in the middle. Give $D_j=L(T^j)RZ$ the restriction $\gamma_j$
of the induced norm on $L(X^j)RZ$, also for $j=n$. The inclusions
and projections of the separate summands of $\Xi$ are integral and
preserve the preceding filtrations, so taking the corresponding
partial-sum subquotient gives the same norm as using that summand
alone. Hence for $0\le j<n$ we have $E_{i,j}=L(PP^*T^j)RZ$ with
these induced norms. Set
\[
   A=L(KP^*T^j)RZ,\qquad B'=L(PST^j)RZ,\qquad
   \Theta_j=w(P)^2w(D_j)\theta_{i,j}.
\]
The last expression is the defect for $A,B'$ just computed.
In particular, restricting further to $L(TT^j)RZ$ gives precisely
$\gamma_{j+1}$ by transitivity of restriction.

Insert $\coev_P$ to obtain $h:D_j\to A+B'$. The insertion is integral
on the ambient words and preserves the outer filtrations, so it remains
integral for the induced ambient norm. The identity
$(q\tens1)\coev_P=\iota$ puts the image in $A+B'$ since
$\iota$ factors through $BS$, the image of $PS$ under $q\tens1$,
and $\ker(q\tens1)=KP^*$. For $x\in H_k(D_j)$ write
$h(x)=a+b'$ with $a\in H_k(A)$ and $b'\in H_k(B')$.
Applying $q$ in the $P$ position kills $a$ and gives the insertion
of $\iota$ into $x$. The defining pullback of $T$, preserved by
tensoring and by $H_k$, now gives $b'\in H_k(D_{j+1})$ and
$p_jb'=x$, where $p_j:D_{j+1}\to D_j$ contracts the first $T$
by $\ell$. If $\beta$ is the addition quotient norm on $A+B'$,
then
\[
                  (p_j)_*\gamma_{j+1}\ge h^*\beta .
\]
Indeed $\gamma_{j+1}(b')$ dominates the minimum of the values of
$a$ and $b'$, and the supremum of these minima is $\beta(h(x))$.
Here a subscript $*$ denotes a quotient norm and a superscript $*$
a pullback norm.
Write $\eta$ for the ambient norm restricted to $A+B'$ and put
$\rho_j=p_0\cdots p_{j-1}:D_j\to D_0$, with $\rho_0=\id$. We have
$\gamma_j\le h^*\eta$ by integrality of insertion, and $\beta\le\eta$.
Consequently
\begin{align*}
 v((\rho_j)_*\gamma_j)-v((\rho_{j+1})_*\gamma_{j+1})
    &\le v((\rho_j)_*h^*\eta)-v((\rho_j)_*h^*\beta)\\
    &\le v(\eta)-v(\beta)=\Theta_j .
\end{align*}
For the second inequality, restrict the ordered pair along $h$,
which is monic since $\coev_P$ is split monic, then pass to the
quotient by $\ker\rho_j$. Summing gives, for $\pi=\rho_n$,
\[
                 v(\pi_*\gamma_n)\ge v(\gamma_0)-\sum_{j<n}\Theta_j .
\]

\smallskip\noindent
\textit{The lower bound.}
For the converse estimate we need only one projection, regardless
of the number of preceding filtrations. Let $\widetilde L$
and $\widetilde R$ be the outer words before any of those filtrations.
For each middle object $H$ the selected subquotient has the form
\[
 LHRZ=U_1(H)/U_0(H),\qquad
 U_0(H)\subset U_1(H)\subset \widetilde L H\widetilde R Z.
\]
Indeed, at each step pull back the next subobjects through the preceding
quotient. This description also gives the prescribed norm when $H$ is
a word. On each multiplicity space, for $V_0\subset V_1\subset V$,
the norm on $V_1/V_0$ induced from $V/V_0$ is the quotient of the
restriction to $V_1$, since every representative of a class in
$V_1/V_0$ already lies in $V_1$. Successive quotients are transitive.
Moreover, all the earlier conditions are on the outer factors, so
their inverse images $U_a(H)$ are functorial in $H$.

Fix $x\in H_k(D_n)$ and view it in $H_k(LX^nRZ)$. Lift it at its
attained value $\gamma_n(x)$ to $H_k(U_1(X^n))$. Choose a single
idempotent $e_n$ on the word $X^n$ with image $T^n$ and $s(e_n)\ge-c$
by the uniform projection bound. Acting on the middle factor preserves
both $U_a(X^n)$ and fixes the class $x$. The resulting representative
has value at least $\gamma_n(x)-c$ in the ambient word and belongs to
$H_k(U_1(T^n))$ by functoriality, factoring $e_n$ through its image.
Contract its middle by $\ell^{\tens n}$. The contraction estimate for
the ambient words gives a representative of $\pi x$ of value at least
$\gamma_n(x)+n\delta-c$. Hence
\[
        \gamma_0(\pi x)\ge \gamma_n(x)+n\delta-c .
\]
For a tensor power of a fixed projection the loss could be $nc$.
Passing to the quotient by $\ker\pi$ and taking determinants gives
\[
 (n\delta-c)w(D_0)\le v(\gamma_0)-v(\pi_*\gamma_n)
                           \le\sum_{j<n}\Theta_j .
\]
Since $w(D_j)=w(T)^j w(D_0)$, equation~\eqref{small} now gives
\[
 n\delta-c\le w(P)^2\sum_{j<n} w(T)^j\theta_{i,j}
                  \le w(P)^2\frac{2Cw(\Xi)}{m}.
\]
Letting $m$ tend to infinity contradicts $n\delta>c$.
\end{proof}

\section{The diagonal action and the trace}\label{sec:diagonal}
We first deduce the partial trace inequality of \cite[Proposition 7.1]{K}
in the setting of Proposition~\ref{sn}. The two norms in this inequality
are taken on maps between words, even when the object over which
we trace has no prescribed lift.

\begin{lemma}\label{partial}
Let $X$ be a word, $B$ a nonzero object of $\E$ and $L:XB\to B$.
Define $L^{[0]}=\id_B$ and $L^{[j+1]}=L(1_X\tens L^{[j]})$.
Choose $p:W\to B$ and $i:B\to W$ with
$pi=\id_B$ and $W$ a word. For every $m\ge1$,
\[
 m\,s(\ptr_B L)\ge s(A_m),\qquad
 A_m=iL^{[m]}(1_{X^m}\tens p),\qquad
 \ptr_B L=\evr_B(L\tens 1_{B^*})(1_X\tens\coev_B).
\]
\end{lemma}
\begin{proof}
Take $\lambda\ne0$ of value $s(A_m)/m$, or of arbitrary value if $A_m=0$.
We realize the iteration by a cyclic shift on the word
$P=\bigoplus_{0\le j<m}X^j W$. Let $q:P\to B$ have components
$\lambda^{-j}L^{[j]}(1_{X^j}\tens p)$. This is an epimorphism since
its zeroth component is $p$. Define $M:XP\to P$ by sending the $j$th
summand to the next by $\lambda\id_{X^{j+1}W}$ for $j<m-1$, and the
last one to $W$ by $\lambda^{1-m}A_m$.
The last component has value $(1-m)\nu\lambda+s(A_m)\ge\nu\lambda$.
Thus $s(M)\ge\nu\lambda$. The recursion for $L^{[j]}$ and the
identity $pi=\id_B$ at the last step give $qM=L(1_X\tens q)$.

For each $\varepsilon>0$, Lemma~\ref{lift} gives $t_0:Y\to PB^*$ and $a:Y\to\one$,
$a\ne0$, such that
\[
 t=(1_P\tens q^*)t_0,\qquad (q\tens1)t_0=\coev_B a,\qquad
 s(t)>s(a)-\varepsilon .
\]
These follow by identifying $S$ with $B^*$ in the pullback. Sliding $q^*$
across the evaluation gives
\[
 \evr_P(M\tens1_{P^*})(1_X\tens t)
       =\evr_B(qM\tens1_{B^*})(1_X\tens t_0)=(\ptr_B L)\tens a .
\]
By the tensor equality in \eqref{eq:s},
\[
 s(\ptr_B L)+s(a)\ge \nu\lambda+s(t)>\nu\lambda+s(a)-\varepsilon .
\]
Cancel the finite value $s(a)$ and let $\varepsilon\downarrow0$.
If $A_m=0$, we may let $\nu\lambda$ grow without bound, so
$\ptr_B L=0$.
\end{proof}

\subsection{The representing object}
Return to $\M=\cZ(\C)$ and denote the forgetful functor by
$F:\M\to\C$. It is dominant since the induction of each $J\in\C$
contains $J$ after forgetting, as the term indexed by the unit in
\cite[Proposition 5.4]{ENO}. We apply Proposition~\ref{sn} to
\[
  F\bo F:\D=\M\bo\M^{\leftarrow}\longrightarrow
               \E=\C\bo\C^{\leftarrow}.
\]
The superscript $\leftarrow$ reverses tensor order, leaving arrows
unchanged. In the reversed factor left and right dualities exchange
roles, and the half-braiding of $V$ with $Z$ is
$c_{V,Z}^{-1}:ZF(V)\to F(V)Z$. Accordingly the braiding of
$\M^{\leftarrow}$ is $c_{V,W}^{-1}:WV\to VW$.

For external products in $\D$ take the projective tensor norm of
the two $r$-norms, reading the second word backwards, and use the
minimum on direct sums. Composition and tensor product are integral
by testing on pure tensors. The structural isomorphisms, their
inverses, the cups and the caps are integral in each factor.
The trace pairing factors, since reversal preserves the
spherical trace. In orthonormal bases its matrix and its inverse
are tensor products of the corresponding matrices in the two
factors. Lemma~\ref{rn} thus gives $0\le r^\#-r\le4\nu D$.
We write $s$ for the resulting norm on word spaces in $\E$.

Let $(A\bo A')\bul Z=AZA'$ and form
\[
        B=\bigoplus_{J\in\Irr\C} J\bo J^*,\qquad
        \beta=(\evr_J)_J:B\bul\one\to\one,\qquad d_B=D.
\]
The object $B$ represents the functor $R\mapsto\Hom_\C(R\bul\one,\one)$.
Indeed, the natural map
\[
 \Hom_\E(R,B)\longrightarrow\Hom_\C(R\bul\one,\one),\qquad
 g\longmapsto\beta(g\bul\one)
\]
is an isomorphism for $R=J\bo K$ simple. Both spaces vanish unless
$K\simeq J^*$, in which case the inclusion of the corresponding summand
maps to the right evaluation, which spans the target.
For $U\in\C$ put $X_U=U^*\bo U$ and define $L_U:X_UB\to B$ by
\[
       \beta(L_U\bul\one)=\ev_U(1_{U^*}\tens\beta\tens 1_U).
\]
For $U,V\in\C$ we have $X_U X_V=X_{VU}$ and
$L_U(1_{X_U}\tens L_V)=L_{VU}$ since evaluation of $VU$ first
contracts $V$, then $U$. In particular $(L_U)^{[m]}=L_{U^m}$.

\begin{lemma}\label{diag}
If $U=F(V)$ for a word $V$ in $\M$, then $s(\ptr_B L_U)\ge0$.
\end{lemma}
\begin{proof}
Choose a word retraction $W\xrightarrow{p}B\xrightarrow{i}W$ with
$pi=\id_B$. For every simple $Y$ of $\M$ choose $r$-orthonormal columns
$b:Y\to V^m$ and composition-dual rows $p_b$. Representability above gives
\[
 L_{U^m}=\sum_{Y,b}L_{FY}
      \big((F(b)^*\bo F(p_b))\tens\id_B\big),
\]
since after evaluation the sum inserts $\sum_{Y,b}F(b)F(p_b)=\id_{U^m}$.
Here $r(b^*)=0$ by bending, and $r^\#(p_b)=\nu d_Y$ since the
pairing with $p_b$ is $d_Y$ times a coordinate functional. Thus
$r(p_b)\ge\nu d_Y-2\nu D$ by Lemma~\ref{rn}. Put
$C_Y=iL_{FY}(\id_{X_{FY}}\tens p)$. Although $B$ need not be a word,
the $C_Y$ are maps between words. The other factor in each term
of $A_m$ is the image of $(b^*\bo p_b)\tens 1_{\widetilde W}$,
where $\widetilde W$ is the chosen lift of $W$. Thus \eqref{eq:s}
gives
\[
 s(A_m)\ \ge\ \min_{Y\in\Irr\M}\{s(C_Y)+\nu d_Y\}-2\nu D .
\]
The bound is independent of $m$. Divide by $m$ and apply
Lemma~\ref{partial} as $m\to\infty$.
\end{proof}

\subsection{The inverse of the trace pairing}\label{sec:inverse-trace}
For an arbitrary object $V$ and bases $(f_a),(g_a)$ of $\End_\C(V)$
dual for the spherical trace, put
\[
            \Omega_V=D\sum_a f_a\bo g_a\in\End_\E(V\bo V).
\]
This definition is independent of the bases. Write $M_X=\Hom_\C(X,V)$
for the multiplicity space of the simple $X$. On the $X$-block of
$\End_\C(V)$ the trace dual of a matrix unit $E_{ab}$ is $E_{ba}/d_X$.
Thus on the multiplicity spaces of $V\bo V$ we have
\begin{equation}\label{eq:flip-diagonal}
 \Omega_V\big|_{M_X\tens M_Y}=
 \begin{cases}
      (D/d_X)\,\mathrm{flip} & X=Y,\\
      0 & X\ne Y .
 \end{cases}
\end{equation}
The reversal of tensor order in the second factor leaves composition
of endomorphisms unchanged.

\begin{proof}[Proof of Theorem~\ref{main} in the spherical case]
Choose once and for all a word in $\M$ whose image $G$ contains
every simple of $\C$. For instance, decompose the central induction
of $\bigoplus_{X\in\Irr\C}X$ into simples. We show that
$s(\Omega_G)\ge0$.

Put $P=G\bo\one$, $Q=\one\bo G$, $U=G^*G$ and $R=\ptr_B L_U$.
We identify $U^*=G^*G^{**}$ with $G^*G$ using the inverse pivotal
map of $G$. This identification is isometric by \eqref{eq:s}.
Then $X_U=P^*PQQ^*$ and we can bend $R$ to the endomorphism
\[
 T=(1_P\tens R\tens1_Q)
            (\coev_P\tens1_{PQ}\tens\coevr_Q)\in\End_\E(PQ).
\]
Writing $G=F(V)$, we see that $U$ lifts to the word $V^*V$.
Lemma~\ref{diag} gives $s(R)\ge0$, and the two cups have nonnegative
value by \eqref{eq:s}. Hence $s(T)\ge0$. For $f,g\in\End_\C(G)$ let
$\xi_f=\ev_G(1_{G^*}\tens f)$ and $u_g=(1_{G^*}\tens g)\coevr_G$.
Closing the $P$ and $Q$ strands against $f$ and $g$ gives
\[
 \tr_{PQ}((f\bo g)T)=R(\xi_f^*\bo u_g)
         =D\,\xi_f u_g=D\,\tr_G(fg).
\]
To check the first equality, expand $R$ as a sum of terms
$\xi_h\bo\xi_k$, identifying $U^*$ with $G^*G$. In the displayed
definition of $T$ such a term gives $h\bo k$ by the two triangle
identities. In the second factor $\coevr_Q$ is read in the original
tensor order as $\coev_G$. Moreover
$\xi_f^*=(f^*\tens1)\coev_{G^*}=u_f$ under the pivotal identifications,
and $\xi_h u_f=\tr_G(hf)$. This gives the claimed equality term by
term. For the middle equality, the map
$L_U((\xi_f^*\bo u_g)\tens1_B)$ is $(\xi_f u_g)\id_B$ by applying
$\beta$ and using representability. This calculation uses only spherical
duality.

Duality of the bases defining $\Omega_G$ gives
\[
 \tr_{PQ}((f\bo g)\Omega_G)
       =D\sum_a\tr_G(ff_a)\tr_G(gg_a)=D\,\tr_G(fg).
\]
Perfection of the product trace pairing therefore gives $T=\Omega_G$,
so $s(\Omega_G)\ge0$.

For each simple $X$ let $p_X\in\End_\C(G)$ be an idempotent projecting onto one copy of
$X$. The word spaces contain all underlying morphisms, so $s$ is
defined on $e_X=p_X\bo p_X\ne0$. The flip fixes the tensor square
of the line selected by $p_X$. Thus \eqref{eq:flip-diagonal} gives
$\Omega_G e_X=(D/d_X)e_X$. Consequently
\[
      \nu(D/d_X)+s(e_X)=s(\Omega_G e_X)
                   \ge s(\Omega_G)+s(e_X)\ge s(e_X).
\]
Cancelling the finite value $s(e_X)$ gives $\nu(D/d_X)\ge0$ for
every $X$ at the chosen place. Since the place was arbitrary, the
spherical assertion follows.
\end{proof}

In fact, \eqref{eq:flip-diagonal} shows that the polynomial
$t\prod_{X\in\Irr\C}(t^2-(D/d_X)^2)$ annihilates every $\Omega_V$.
Its coefficients are algebraic integers by the theorem, so each
$\Omega_V$ is integral over $\ZZ$ by transitivity. Conversely, integrality
of $\Omega_G$ alone implies spherical divisibility, since every $D/d_X$
occurs as an eigenvalue.

\clearpage
\section{Gradings and module categories}\label{strong}

\subsection{The adjoint subcategory}
The neutral component of the universal grading of a fusion category
$\C$ is $\C_{\rm ad}$ \cite[Proposition 2.3]{DGNO}. The corresponding
refinement of Theorem~\ref{main} is as follows.

\begin{proposition}\label{grading}
For every simple object $X$ of a fusion category $\C$,
\[
                  \frac{\dim(\C_{\rm ad})}{|X|}\in\OO .
\]
If $\C$ is pseudo-unitary, then
$\FP(\C_{\rm ad})/\FP(X)\in\OO$.
\end{proposition}
\begin{proof}
Write $\C=\bigoplus_{u\in U(\C)}\C_u$ for the universal grading.
For $n\ge1$ take the full fusion subcategory
\[
      \C^{[n]}=\bigoplus_{u\in U(\C)}\C_u^{\bo n}
                   \ \subset\ \C^{\bo n}
\]
supported on the diagonal subgroup of $U(\C)^n$. It contains
$X^{\bo n}$ and is faithfully graded by $U(\C)$ with neutral
component $(\C_{\rm ad})^{\bo n}$. By \cite[Corollary 4.28]{DGNO}
and Theorem~\ref{main},
\[
       |U(\C)|\left(\frac{\dim(\C_{\rm ad})}{|X|}\right)^n
         =\frac{\dim(\C^{[n]})}{|X^{\bo n}|}\in\OO .
\]
The valuation observation in Section~\ref{sec:reduction} removes the
fixed factor $|U(\C)|$. In the pseudo-unitary case $|Y|=\FP(Y)$
for every simple $Y$, so $\dim(\C_{\rm ad})=\FP(\C_{\rm ad})$.
\end{proof}

Applying Proposition~\ref{grading} to $\langle X\rangle$ gives
\[
              \frac{\dim(\langle X\rangle_{\rm ad})}{|X|}\in\OO .
\]
For pseudo-unitary ribbon categories the adjoint-subcategory
divisibility was obtained by Burciu \cite[Theorem 1.1]{Bur}.

Every faithful grading of $\C$ by a group $G$ is induced by a
surjection $\pi:U(\C)\to G$ \cite[Corollary 3.7]{GN}. Its neutral
component $\C_e$ is faithfully graded by $\ker\pi$ with neutral
component $\C_{\rm ad}$. Thus \cite[Corollary 4.28]{DGNO} gives
\[
      \frac{\dim(\C_e)}{|X|}
        =|\ker\pi|\,\frac{\dim(\C_{\rm ad})}{|X|}\in\OO .
\]
If $\C$ is pseudo-unitary, it follows that
$\FP(\C_e)/\FP(X)\in\OO$. Conversely, the universal grading gives
Proposition~\ref{grading} from the assertion for all faithful gradings.

For a semisimple Hopf algebra $H$ with largest central Hopf subalgebra
$K$, the universal grading of $\Rep(H)$ has neutral component of
dimension $\dim H/\dim K$ by \cite[Theorem 3.8]{GN}. In particular
$\dim V$ divides this index for every simple $H$-module $V$.

\subsection{Internal Homs and the normalization of a block}\label{sec:blocks}
For $\N$ as in Theorem~\ref{module}, put $m_J=\FP_\N(J)$ and
write $[J,K]$ for the object representing
$U\mapsto\Hom_\N(UJ,K)$. In our normalization the formula
of \cite[\S2.5, (2)]{ENOh} reads
\begin{equation}\label{eq:internal-dim}
               \FP([J,K])=m_Jm_K\qquad(J,K\in\N).
\end{equation}
Here $J$ and $K$ are arbitrary objects. Indeed, for fixed $J$ put
$h(K)=\FP([J,K])$. Rigidity gives $[J,UK]\simeq U[J,K]$, so $h+m$
is a module dimension function strictly positive on simples.
Uniqueness up to scale \cite[Proposition 8.7]{ENO} gives $h=c\,m$.
The multiplicity of $U$ in $[J,K]$ for simple $U,K$ is the
multiplicity of $K$ in $UJ$. Consequently
\[
 c\,\FP(\C)=\sum_{K\in\Irr\N} h(K)m_K
           =\sum_{U\in\Irr\C}\FP(U)m_{UJ}
           =\FP(\C)m_J .
\]
In particular the internal end $H_J=[J,J]$ has dimension $m_J^2$.

Take a nonzero block $\A_{ij}$ of a multifusion category $\A$ and
put $\C=\A_{ii}$, $\C'=\A_{jj}$. Write $\delta_i=\FP_\C$ and
$\delta_j=\FP_{\C'}$. For arbitrary $J\in\A_{ij}$ and $K\in\A_{ji}$
we have the cyclic symmetry
\[
                    \delta_i(JK)=\delta_j(KJ).
\]
Indeed, suppose $JK\ne0$ and choose a simple $U\in\C'$ maximizing
$c=\delta_i(JUK)/\delta_j(U)$. Testing at the unit gives $c>0$.
By additivity $\delta_i(JVK)\le c\,\delta_j(V)$ for all $V\in\C'$.
Applying this to $V=KJU$ gives
\[
 \delta_i(JK)\delta_i(JUK)=\delta_i(J(KJ)UK)
       \le c\,\delta_j(KJ)\delta_j(U)
       =\delta_j(KJ)\delta_i(JUK).
\]
Cancelling the positive factor proves $\delta_i(JK)\le\delta_j(KJ)$,
which is automatic when $JK=0$. Interchange $J,K$ for the reverse
inequality.

The left $\C$-module category $\A_{ij}$ is indecomposable since
for simple $J,K$ in this block, $K$ is a summand of $(KJ^*)J$.
Here $[J,K]\simeq KJ^*$ by rigidity. Applying
\eqref{eq:internal-dim} in both blocks and using cyclic symmetry gives
\begin{equation}\label{eq:two-ends}
       m_J^2=\FP_\C(JJ^*)=\FP_{\C'}(J^*J)=m_{J^*}^2 ,
\end{equation}
where $m_{J^*}$ is computed in $\A_{ji}$. Summing over the simples
of $\A_{ij}$ gives $\FP(\C)=\FP(\C')$.

Similarly, since $\A_{ij}\ne0$, the units
$\one_i,\one_j$ belong to the same indecomposable summand of $\A$.
On that summand \cite[Proposition 2.17]{ENO} gives
\begin{equation}\label{eq:blocksum}
       \dim(\C)=\sum_{J\in\Irr\A_{ij}}|J|^2=\dim(\C').
\end{equation}

\subsection{Exchanging the two factors}\label{sec:exchange}
The grading argument of Proposition~\ref{grading} requires a fusion
category. In the block $\A_{ij}$ the source and target units may
be different. We place $J$ and $J^*$ in opposite factors and use the
transposition to match their supports. This realizes their external
product as an odd simple in a fusion category whose neutral component
has global dimension $\dim(\C)^2$.

Let $\sigma$ exchange the factors
of $\A\bo\A$. Form the crossed product by the group of order two,
with multiplication $(U,g)(V,h)=(U\,g(V),gh)$, and take its corner
at $e=\one_i\bo\one_j$ in the trivial degree. The corner $\B$ is a
fusion category since it is closed under duality and $e$ is simple.
The left and right supports of an odd coefficient are $e$ and
$\sigma(e)$, respectively. Hence the two components are
\[
       \B_0=\C\bo\C',\qquad \B_1=\A_{ij}\bo\A_{ji}.
\]
This also works for $i=j$. The grading is faithful, so with
$D=\dim(\C)$ we have $\dim(\B)=2D^2$ and $\FP(\B)=2\FP(\C)^2$
by \cite[Proposition 2.21 and Corollary 4.28]{DGNO}.

Consider the odd simple $Y=(J\bo J^*,\sigma)$. We claim that
\begin{equation}\label{eq:Y}
             |Y|^2=(|J|^2)^2,\qquad \FP(Y)=m_J^2 .
\end{equation}
For a simple odd coefficient $U$, the dual of $(U,\sigma)$ is
$(\sigma(U^*),\sigma)$ with coevaluation $\coev_U$ and evaluation
$\sigma(\ev_U)$. Given $v:U\to U^{**}$ invertible, the two traces
are $t_U(v)$ and $\sigma(t_{U^*}((v^{-1})^*))$. Transport from
$\sigma(e)$ to $e$ preserves the latter scalar. Thus the squared
norm is that of the coefficient, giving the first identity by
multiplicativity and $|J^*|^2=|J|^2$. For the second, use
\[
                  Y^2\simeq(JJ^*\bo J^*J,1)
\]
and \eqref{eq:two-ends}.

Applying the faithful grading consequence of Proposition~\ref{grading}
to the order-two grading of $\B$ gives $\dim(\B_0)/|Y|\in\OO$.
By \eqref{eq:Y} we have
\[
 \left(\frac{\dim(\B_0)}{|Y|}\right)^2
                =\left(\frac{D^2}{|J|^2}\right)^2 .
\]
This gives $D^2/|J|^2\in\OO$ without a choice of square root for
the norm in a nondiagonal block.
If $\C$ is pseudo-unitary then so is $\B$ by the dimension formulas.
The same grading then gives $\FP(\C)^2/m_J^2\in\OO$, hence
$\FP(\C)/m_J\in\OO$. In this case we obtain also
\begin{equation}\label{eq:block-pu}
                         |J|^2=m_J^2 .
\end{equation}
Indeed \eqref{eq:Y} gives $|J|^2=\pm m_J^2$ for each $J$. Both
families sum to $\FP(\C)$ by \eqref{eq:blocksum} and the normalization
of $m$. All the signs must therefore be positive.

\begin{proof}[Proof of Theorem~\ref{module}]
Take $\N_1=\C$ and $\N_2=\N$. The linking category with blocks
$\A_{ij}=\Fun_\C(\N_i,\N_j)$ and composition in diagram order is
multifusion by \cite[Theorems 2.15--2.16]{ENO}. Evaluation at the
unit identifies $\A_{11}$ with $\C$ and $\A_{12}$ with $\N$ as a
left $\C$-module category. The inverse in the latter identification
sends $J$ to the module functor $U\mapsto UJ$. Thus both the squared
norm and the normalized module dimension in the theorem are exactly
those used in the block argument.
\end{proof}

\begin{corollary}\label{equiv}
The following two assertions are equivalent.
\begin{enumerate}
\item For every complex fusion category $\C$ and every simple $X$,
$\FP(\C)/\FP(X)$ is an algebraic integer.
\item Every complex fusion category has the strong Frobenius property.
\end{enumerate}
\end{corollary}
\begin{proof}
Assume (1). For any faithful grading by $G$, form the diagonal
powers as in the proof of Proposition~\ref{grading}, using $G$ in
place of $U(\C)$. By \cite[Proposition 2.21]{DGNO} their
Frobenius--Perron dimensions are $|G|\FP(\C_e)^n$. Thus (1) and
the same valuation argument give $\FP(\C_e)/\FP(X)\in\OO$.
Use this with $\B$ and $Y$ from \eqref{eq:Y} to get
$\FP(\C)^2/m_J^2\in\OO$ and take a square root. Conversely, use
the regular module category.
\end{proof}

The quantifier over categories is essential to this argument. For a
given $\C$ the proof uses ordinary divisibility in categories built
from its module categories and in their diagonal powers.

\subsection{Why the trace matters}\label{sec:why-trace}
The product of the Fibonacci category with its Yang--Lee conjugate has
global dimension $5$ and Frobenius--Perron dimension $5(3+\sqrt5)/2$
\cite[Remark 8.26]{ENO}. Thus Galois conjugation alone cannot pass
between the two divisibility questions. Moreover, some categorifiable
fusion rings admit no pseudo-unitary categorification \cite[Theorem 1]{Sch}.

In the proof of Theorem~\ref{main} the two dimension functions
serve different purposes. Frobenius--Perron dimensions give positive
weights on subquotients in Section~\ref{lifting}. The trace in
Section~\ref{sec:diagonal} must also be compatible with closing a
strand by a cup and a cap. The following example shows where the
integrality estimate can fail if the same positive weights are used
in the trace. Indeed, put
$\tau_W(f)=\sum_i\FP(i)\tr_{\lin}(f_i)$ in simple blocks and define
the adjoint $E$ of $f\mapsto f\tens1_{V^*}$ by
\[
             \tau_V(f E(a))=\tau_{VV^*}((f\tens1)a).
\]
For $a=\coev_V\evr_V$ cyclicity across the unit gives
\[
 \tau_{VV^*}((f\tens1)a)
 =\evr_V(f\tens1)\coev_V=\tr_V(f)
 =\sum_J d_J\tr_{\lin}(f_J).
\]
Comparing the two functionals on each matrix block shows that
$E(a)$ acts there by $d_J/\FP(J)$.

Apply $\sqrt{13}\mapsto-\sqrt{13}$ to an algebraic
spherical model of the unitary rank-four Haagerup even part
\cite[Remark 1.9(ii)]{O}, \cite[\S2.20]{GrossS}. Its fusion rules
are unchanged, so the resulting category has a simple $J$ with
\[
      \FP(J)=\frac{1+\sqrt{13}}2,\qquad
      d_J=\frac{1-\sqrt{13}}2,\qquad
      \frac{d_J}{\FP(J)}=\frac{-7+\sqrt{13}}6 .
\]
The last number has valuations $-1$ and $1$ at the two places above
$3$. Indeed $(1+\sqrt{13})/2$ has norm $-3$ and its minimal
polynomial $t^2-t-3$ has distinct roots $0,1$ modulo $3$.
Use Proposition~\ref{sn} for the forgetful functor
$\cZ(\C)\to\C$ at the place of negative valuation. Choose a word $V$
containing $J$, and let $e$ project onto a copy of $J$. We have
$s(a)\ge0$, but $E(a)e=(d_J/\FP(J))e$ gives
$s(E(a))\le s(E(a)e)-s(e)=-1$. The based ring itself satisfies
Frobenius--Perron divisibility by Corollary~\ref{pseudo}.

\section{Restriction and local divisibility}\label{sec:restrict}

We now prove the local theorem. The two dimensions require separate
checks. Internal ends determine the normalization of Frobenius--Perron
dimension. To compare squared norms, we construct a smaller multifusion
category in which the duality maps of the given object are unchanged.

Let $J$ be simple in a block $\A_{ij}$ and let $\E\subseteq\A_{ii}$
be any fusion subcategory. Write $\E J$ for the full subcategory
of summands of $UJ$ with $U\in\E$. This is the indecomposable
component of $J$ upon restriction to $\E$, since its simples are
connected to $J$ and its complement is stable under $\E$ by rigidity.

\begin{samepage}
\begin{lemma}\label{lem:minimal}
The least fusion subcategory $\E$ for which
$\FP_{\E J}(J)=\FP_{\A_{ij}}(J)$ is $\D_J=\langle JJ^*\rangle$.
\end{lemma}
\begin{proof}
The internal end of $J$ over $\E$ is the sum $(JJ^*)_\E$ of the
isotypic components of $JJ^*$ belonging to $\E$, since this object
represents $U\mapsto\Hom(UJ,J)$ on $\E$. By \eqref{eq:internal-dim},
\begin{equation}\label{eq:res-end}
  \FP_{\E J}(J)^2=\FP((JJ^*)_\E)\le\FP(JJ^*)=\FP_{\A_{ij}}(J)^2 .
\end{equation}
Positivity gives equality precisely when $JJ^*\in\E$.
\end{proof}
\end{samepage}

\begin{proof}[Proof of Theorem~\ref{local-main}]
For $\E\supseteq\D_J$, \eqref{eq:res-end} gives
$\FP_{\E J}(J)=\sqrt{\FP(JJ^*)}$. Applying the strong Frobenius
property of $\E$ to $\E J$ gives the asserted divisibility.
By Theorem~\ref{module} this applies in particular to pseudo-unitary $\E$.

For the categorical assertion we must retain the two traces of $J$.
If $i=j$, first place $J$ in the off-diagonal block of the matrix
multifusion category $\operatorname{Mat}_2(\A_{ii})$. This just
labels the source and target of each duality map and preserves its
trace scalar. We may therefore assume $i\ne j$. Inside the corner of $\A$
with unit $\one_i\oplus\one_j$,
take the full summand-closed multifusion subcategory generated by
$\E,\one_j,J,J^*$. The $(i,i)$-block is exactly $\E$ and the
$(i,j)$-block is $\E J$.
Indeed, each occurrence of $J$ in a composable word starting at $i$
is followed by $J^*$ unless it is the last letter, after omitting
unit factors. Each such pair contributes $JJ^*\in\E$. The original
cups and caps are morphisms in this subcategory, so its squared norm
of $J$ is unchanged. Section~\ref{sec:exchange} applied to these
blocks gives $\dim(\E)^2/|J|^2\in\OO$.
\end{proof}

In the same setting, with $JJ^*\in\E$, applying \eqref{eq:blocksum}
in the smaller category also gives
\begin{equation}\label{eq:local-sum}
   \dim(\E)=\sum_{K\in\Irr(\E J)}|K|^2
          =\sum_{\substack{K\in\Irr\A_{ij}\\ KJ^*\in\E}}|K|^2 .
\end{equation}
Indeed, $K$ is a summand of some $UJ$ with $U\in\E$ precisely when
$KJ^*\in\E$. One direction uses $UJJ^*\in\E$ and the other uses
that $K$ is a summand of $(KJ^*)J$.

\begin{corollary}\label{cor:internal}
For $\N$ as in Theorem~\ref{module} and $J\in\Irr\N$ put
$\D_J=\langle H_J\rangle$, where $H_J=[J,J]$. Then
\[
           \frac{\dim(\D_J)^2}{|J|^2}\in\OO.
\]
If $\D_J$ has the strong Frobenius property, then
$\FP(\D_J)/\FP_\N(J)\in\OO$.
\end{corollary}
\begin{proof}
Use the linking category in the proof of Theorem~\ref{module}.
Under evaluation at the unit, $JJ^*$ represents
$U\mapsto\Hom_\N(UJ,J)$. Now apply Theorem~\ref{local-main}
and \eqref{eq:internal-dim}.
\end{proof}

For the regular module category, $H_X=XX^*$ and $m_X=\FP(X)$.
Taking a square root in Theorem~\ref{local-main} gives
\eqref{eq:intro-local}. Its positive counterpart follows from
$\FP(XX^*)=\FP(X)^2$ when $\D_X$ has the strong Frobenius
property. If $\C$ is integral,
$\D_X$ is integral and hence pseudo-unitary. The quotient
$\FP(\D_X)/\FP(X)$ then belongs to $\ZZ$ since it is rational.

\section{Comparison with the adjoint subcategory}\label{sec:comparison}

For a fusion subcategory $\E\subseteq\C$, both
$\dim(\C)/\dim(\E)$ and $\FP(\C)/\FP(\E)$ are algebraic integers
by \cite[Theorem 3.1]{Yu} and \cite[Proposition 8.15]{ENO},
respectively.
Thus replacing $\langle X\rangle_{\rm ad}$ by
$\D_X$ strengthens the grading bound. We determine exactly when
these subcategories coincide.

\subsection{When the two bounds agree}
We first record two facts used in the comparison.
For any simple $Y$ of a fusion category, every simple of
$\langle Y\rangle$ occurs in a nonnegative tensor power of $Y$.
Indeed let $S$ be the set of constituents of these powers and put
$R_S=\sum_{Z\in S}\FP(Z)[Z]$. Stability under left multiplication
by $Y$ and comparison with the regular element of $\langle Y\rangle$
give $[Y]R_S\le\FP(Y)R_S$ coefficientwise. Indeed, outside $S$
both sides vanish, and on $S$ replacing $R_S$ on the left by the
full regular element gives the coefficient on the right. Applying $\FP$ forces
equality. Comparing unit coefficients yields $Y^*\in S$, so the
constituents of all words in $Y,Y^*$ belong to $S$.

Even when $\D_X$ and $\D_{X^*}$ differ, they have the same global and
Frobenius--Perron dimensions. In fact, for a simple $J\in\A_{ij}$
take $\E=\langle JJ^*\rangle$ in the two-block construction of
Theorem~\ref{local-main}, using a matrix category if $i=j$.
This smaller category is generated by $J,J^*$ and the two simple units.
The letters $J,J^*$ alternate in composable words.
The diagonal blocks are $\langle JJ^*\rangle$ and
$\langle J^*J\rangle$, so the assertion follows from
\eqref{eq:blocksum} and the sum of \eqref{eq:two-ends} over the
simple objects of the off-diagonal block.

\begin{proposition}\label{prop:steps}
For $X$ simple, put $\D_k(X)=\langle X^k(X^*)^k\rangle$, $k\ge1$.
These subcategories increase strictly until they reach
$\langle X\rangle_{\rm ad}$. Moreover,
\begin{equation}\label{eq:criterion}
 \D_X=\langle X\rangle_{\rm ad}
 \quad\Longleftrightarrow\quad X^*X\in\D_X
 \quad\Longleftrightarrow\quad \D_X=\D_{X^*}.
\end{equation}
\end{proposition}
\begin{proof}
Write $W_k=X^k(X^*)^k$. By the universal grading $W_k$ belongs to
$\langle X\rangle_{\rm ad}$. Inserting the unit as a summand of $XX^*$
gives $W_k$ as a summand of $W_{k+1}$. We also have
\[
                 X\D_k(X)X^*\subseteq\D_{k+1}(X).
\]
Indeed $W_k$ is self-dual and contains the unit, and
$XW_k^rX^*$ is a summand of $(XW_kX^*)^r=W_{k+1}^r$ for $r\ge1$,
by inserting $X^*X$ at the $r-1$ junctions. If two successive
subcategories coincide, their common value is closed under
$U\mapsto XUX^*$. Iteration from the unit gives every $W_r$, and
hence every $YY^*$ with $Y$ simple in $\langle X\rangle$, since $Y$
occurs in a power of $X$. Finiteness of the simple set guarantees
stabilization.

If $\D_X=\langle X\rangle_{\rm ad}$, take $Y=X^*$ to obtain
$X^*X\in\D_X$. This inclusion gives $\D_{X^*}\subseteq\D_X$.
Their Frobenius--Perron dimensions agree, so the inclusion is equality.
Conversely, if the two subcategories coincide, then
$X\D_X X^*\subseteq\D_X$ since
$X(X^*X)^rX^*\simeq(XX^*)^{r+1}$. Iteration again gives the adjoint
subcategory.
\end{proof}

\subsection{A direct proof in the braided case}\label{sec:braided-local}
Whenever $X^*X\in\D_X$, Proposition~\ref{grading} applied inside
$\langle X\rangle$ gives \eqref{eq:intro-local} immediately by
\eqref{eq:criterion}. This applies, in particular, when the
Grothendieck ring is commutative, since then $XX^*\simeq X^*X$.

For braided $\C$ one can prove \eqref{eq:intro-local} independently
of Theorem~\ref{main} and of the braid integrality argument.
Put $\B=\langle X\rangle$ and $g=|U(\B)|$. The diagonal subcategory
$\B^{[n]}=\bigoplus_{u\in U(\B)}\B_u^{\bo n}$ of $\B^{\bo n}$ inherits
the braiding. It is faithfully graded by $U(\B)$ with
neutral component $\D_X^{\bo n}$ by \eqref{eq:criterion}. Thus
$\dim(\B^{[n]})=g\dim(\D_X)^n$ by \cite[Corollary 4.28]{DGNO}.

Sphericalize $\B^{[n]}$ once. The lifted braiding gives a fully
faithful tensor functor from the sphericalization to its modular
Drinfeld center $\M_n$
\cite[\S3.4]{O}, \cite[Theorem 10.3]{TV}. A lift $Y$ of $X^{\bo n}$
is still simple in $\M_n$ and has $d_Y^2=|X|^{2n}$, since the
embedding preserves the two traces. The modular dimension formula
\cite[Lemma 1.2]{EtG}, \cite[Proposition 3.3]{ENO} gives
\[
  4g^2\left(\frac{\dim(\D_X)}{|X|}\right)^{2n}
    =\frac{\dim(\M_n)}{d_Y^2}
    =\sum_{T\in\Irr\M_n}
       \frac{S_{TY}}{S_{\one Y}}\frac{S_{T^*Y}}{S_{\one Y}}\in\OO .
\]
Indeed $\dim(\M_n)=(2\dim(\B^{[n]}))^2$ and each ratio of $S$-matrix
entries is an eigenvalue of an integral fusion matrix. Letting $n$
vary removes the constant $4g^2$ by Section~\ref{sec:reduction}.
Taking a square root proves \eqref{eq:intro-local}. For pseudo-unitary
$\C$ this gives $\FP(\D_X)/\FP(X)\in\OO$, recovering the adjoint
bound of \cite[Theorem 1.1]{Bur} in $\langle X\rangle$.

\subsection{A family with strict inclusions}
The following family realizes arbitrarily long strictly increasing chains.

\begin{example}[Cyclic permutation of factors]\label{ex:shift}
For $n\ge2$ let the generator $s$ of the cyclic group $C_n$ shift
the factors of $\Rep(S_3)^{\bo n}$ by one place, sending position
$i$ to $i+1$ modulo $n$. Form the integral fusion category
\[
    \C_n=\Rep(S_3)^{\bo n}\rtimes C_n,\qquad
    (U,g)(W,h)=(U\,g(W),gh).
\]
Let $V_i$ denote the standard two-dimensional representation $V$
in position $i$, with units elsewhere, and put $X=(V_1,s)$.
Since $(U,g)^*\simeq(g^{-1}(U^*),g^{-1})$, for $1\le k\le n$ we have
\[
 X^k=(V_1\cdots V_k,s^k),\qquad
 W_k=X^k(X^k)^*\simeq (V_1^{\tens2}\cdots V_k^{\tens2},1).
\]
The decomposition $V^{\tens2}\simeq\one\oplus\operatorname{sgn}\oplus V$
shows that $W_k$ contains every simple supported in the first $k$
factors of the neutral component, and no others. Hence
$\FP(\D_k(X))=6^k$. At $k=n$ we obtain the entire neutral
component, which contains $\langle X\rangle_{\rm ad}$ by homogeneity.
Also $(V_1,1)X$ contains $(\one,s)$, so $X$ generates $\C_n$.
Consequently
\[
 \FP(\D_X)=6,\qquad \FP(\langle X\rangle_{\rm ad})=6^n,\qquad
 \FP(\C_n)=n6^n .
\]

The adjoint quotient is $6^{n-1}$ times the local quotient.
For $n=2$ these are $18$ and $3$ in a category of dimension $72$.
At every $n$ the same example rules out replacing $\FP(X)$ by $\FP(X)^2$
in the local quotient, since $6/2^2=3/2$.
\end{example}

\section*{Acknowledgments}
Sebastian Burciu was supported by a grant of the Ministry of Research,
Innovation and Digitization, CNCS--UEFISCDI, project number
PN-IV-P1-PCE-2023-0264, within PNCDI~IV.
S\'ebastien Palcoux is supported by the National Natural Science
Foundation of China (NSFC) under Grant No.~12471031.
Ce Shen is supported by BIMSA and the NSFC under Grant No.~12505090.

\end{document}